\documentclass[11pt]{report}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{caption}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\newcommand{\imp}{\supset}
\newcommand{\eqdef}{\mathrel{\overset{\mathrm{def}}{=}}}
\newcommand{\PM}{\emph{Principia Mathematica}}
\newcommand{\Pp}{\textsc{Pp}}
\newcommand{\LT}{\textsc{Logic Theorist}}
\newcommand{\ent}[2]{\smallskip\par\noindent\textbf{$\ast$#1}\quad $#2$\par\nobreak}
\newcommand{\ap}{\mathord{\text{`}}}
\newcommand{\cd}{\mathord{\reflectbox{$D$}}}
\newcommand{\ic}{\mathord{\rotatebox[origin=c]{180}{$\iota$}}}
\newcommand{\uc}{\iota}
\newcommand{\shriek}[1]{#1!}

\newcommand{\animstory}{https://storymaps.arcgis.com/stories/a467b48e71e54a84824c0aeec0682adb\#ref-n-d5ni0Q}
\newcommand{\animlink}[2]{\href{\animstory}{#2}}

\hypersetup{pdftitle={Principia Mathematica to *56: A Commentary},
            pdfauthor={John Hessler}}

\title{\vspace{-1em}\Huge \emph{Principia Mathematica} to $\ast 56$\\[0.4em]
\LARGE A Commentary\\[1.2em]
\large with a Technical Retrospective on the \textsc{Logic Theorist},\\
\large the first program to prove its theorems by machine}
\author{John Hessler\\[2pt]
\normalsize Applied Mathematician \& Computer Scientist\\
\normalsize Relic \{Code\} Lab\\
\normalsize \texttt{jhessle1@jhu.edu}\\[10pt]
\normalsize\itshape A hybrid reader's guide and critical commentary}
\date{December 2026}

\begin{document}
\maketitle

\thispagestyle{empty}
\begin{center}\large\bfseries Abstract\end{center}
\vspace{0.3em}
\begin{quote}\small\noindent
This volume is a commentary on the abridged \emph{Principia Mathematica to $\ast 56$}---the
logical core of Whitehead and Russell's system---paired with a technical retrospective
on the \textsc{Logic Theorist}, the 1956 program of Newell, Shaw, and Simon that was the
first to prove theorems of \emph{Principia} by machine. Across five chapters it follows
the development from five propositional axioms and a single rule of inference, through
quantification and the ramified theory of types, the axiom of reducibility, identity and
the theory of definite descriptions, and the extensional logic of classes and relations,
to the construction of the first cardinal numbers and the threshold of
arithmetic---the point at which, famously, \emph{Principia} stands ready to prove that
$1+1=2$. The treatment is a hybrid of reader's guide and critical commentary: each
chapter opens with motivation---what the authors are securing, and why it comes where it
does---and then proceeds proposition by proposition in modern notation, with attention
to proof strategy, historical context, and the connections to later logic. The
propositional calculus ($\ast 1$--$\ast 5$) is accompanied by a working reconstruction
that mechanically verifies every proposition cited in it; the opening retrospective uses
the same reconstruction to exhibit the machine's own heuristic search, including its
proof of $\ast 2.85$---found shorter than the one printed in \emph{Principia}. Later
chapters, which pass beyond the truth-functional, rest on the primary text and the
secondary literature. The result reads \emph{Principia} from two sides at once: as a
monument of human reasoning and as a problem environment for mechanized proof.
\end{quote}
\clearpage

\chapter*{Preface}
\addcontentsline{toc}{chapter}{Preface}
This volume gathers, in one place, a commentary on the abridged \emph{Principia
Mathematica to $\ast 56$}---the logical core of Whitehead and Russell's system---
together with a technical retrospective on the \textsc{Logic Theorist}, the 1956
program of Newell, Shaw, and Simon that was the first to prove theorems of
\emph{Principia} by machine. The pairing is deliberate. The commentary reads
\emph{Principia} forwards, as a human might; the retrospective shows the same
propositional calculus read by a searching machine. Between them they look at one
book from two sides---as a monument of thought and as a problem environment for
mechanized reason.

The commentary is a hybrid of reader's guide and scholarly commentary. Each chapter
opens with motivation---what the authors are trying to secure, and why it comes where
it does---and continues with commentary on the pivotal propositions, restated in
modern notation, with attention to proof strategy, historical context, and the
connections to later logic. The propositional chapter ($\ast 1$--$\ast 5$) is
truth-functional, and every proposition cited in it has been verified mechanically by
the reconstruction described in the opening chapter; the later chapters, which involve
quantifiers, types, and classes, rest instead on the primary text and the secondary
literature, as their closing notes record. Star-number citations follow the standard
second-edition numbering.

The five chapters may be read independently, but they tell a single story: from five
propositional axioms and one rule of inference, through quantification and the theory
of types, the theory of descriptions, and the extensional logic of classes and
relations, to the definition of the first cardinal numbers and the threshold of
arithmetic---the point at which, famously, \emph{Principia} stands ready to prove that
$1+1=2$.

\bigskip
\noindent\textbf{MSC 2020:}\; 03-03 (Primary);\; 01A60, 00A30, 03A05, 03B05, 03B15,
68V15, 68-03 (Secondary).

\noindent\textbf{ACM CCS 2012:}\; Theory of computation $\to$ Logic $\to$ Proof theory;\;
Theory of computation $\to$ Logic $\to$ Type theory;\; Social and professional topics
$\to$ History of computing;\; Computing methodologies $\to$ Artificial intelligence
$\to$ Automated reasoning.

\noindent\textbf{Keywords:}\; \emph{Principia Mathematica}; Whitehead and Russell;
logicism; propositional calculus; theory of types; axiom of reducibility; theory of
descriptions; \textsc{Logic Theorist}; automated theorem proving; history of logic.

\tableofcontents

\chapter{The \textsc{Logic Theorist}: A Technical Retrospective}
\begingroup\small\itshape\setlength{\parskip}{0.3em}
The \LT{} (LT), built by Allen Newell, J.~Clifford Shaw, and Herbert
A.~Simon at the RAND Corporation and the Carnegie Institute of Technology in
1955--56, is widely regarded as the first computer program engineered to perform
non-numerical, human-like reasoning---the ``first artificial-intelligence
program.'' Its task domain was the propositional calculus of Whitehead and
Russell's \PM{} (PM): it proved $38$ of the first $52$ theorems of Chapter~2 and
found a proof of theorem $\ast 2.85$ shorter than the one printed in PM. This paper
reconstructs how LT worked---its object language and list representation, the five
PM axioms and three rules of inference it inherited, the four proof-finding
\emph{methods} and the \emph{executive} that scheduled them, and the heuristic
``similarity test'' that kept its search tractable---and situates the machine
against the logical monument it adopted as a problem environment. We argue that LT
took over PM's formal system almost unchanged while inverting its intellectual
purpose: where PM sought to \emph{ground} mathematics in logic through complete,
justificatory proof, LT treated proof \emph{discovery} as an empirical, heuristic,
and psychological process. A worked example---the derivation of $\ast 2.85$ found by
the reconstruction---makes the mechanism concrete.
\endgroup\bigskip

\section{Introduction}

In the winter of 1955--56 a collaboration between a RAND systems programmer,
J.~Clifford Shaw, and two researchers who would each become central figures in
cognitive science and artificial intelligence, Allen Newell and Herbert Simon,
produced a program whose ambition was unusual for its moment. Most computing of the
period was numerical; the \LT{} was written to do something that had previously
belonged to mathematicians---to \emph{prove theorems}, and to do so not by an
exhaustive decision procedure but in a manner its authors explicitly intended to
resemble human problem solving. Simon later described the intellectual event with
characteristic immodesty, telling a class early in 1956 that over the holiday he and
Newell had ``invented a thinking machine.'' Before a line of it ran on a computer,
the program was hand-simulated: Newell and Simon wrote its steps onto index cards
and had family members and graduate students each execute one card, so that the
group as a whole enacted the program.

The choice of \PM{} as a proving ground was, by Simon's own account, partly
accidental---a copy sat on his shelf---and by then the ramified system of PM was
regarded as outmoded for foundational work. But the propositional fragment of PM
was ideal for the purpose at hand: a small, completely formal task environment with
a fixed vocabulary, a handful of axioms, sharply defined rules, and a graded
sequence of theorems of increasing difficulty. LT was implemented in the
Information Processing Language (IPL), a list-processing language Newell and Shaw
devised for it and which is a direct ancestor of LISP, and it ran on the JOHNNIAC,
RAND's copy of the Institute for Advanced Study machine. It was demonstrated at the
1956 Dartmouth Summer Research Project on Artificial Intelligence, the meeting that
gave the field its name.

It is easy, from the far side of seventy years of progress, to underestimate how
strange the undertaking was. Computers of the mid-1950s were understood as engines
for arithmetic; the proposal that one might be programmed to \emph{discover} a
proof, and moreover to do so in a way modeled on human thought rather than on a
mathematician's idealized decision procedure, ran against the grain of the machine's
conception. LT was a wager that reasoning is a species of information processing, and
that a symbolic process running on a computer could exhibit it.

This paper is a technical reconstruction. Section~\ref{sec:pm} sets out the
propositional calculus of PM that LT inherited. Section~\ref{sec:rep} describes how
LT represented logical expressions as list structures. Section~\ref{sec:rules}
states the three rules of inference LT could apply, and Section~\ref{sec:methods}
the four \emph{methods}---substitution, detachment, and forward and backward
chaining---by which it reduced a goal to subproblems. Section~\ref{sec:exec}
describes the executive routine and the heuristics, above all the similarity test,
that made the search feasible. Section~\ref{sec:example} works through the
machine's proof of $\ast 2.85$. Sections~\ref{sec:relation}
and~\ref{sec:legacy} then step back to consider LT's relationship to PM and its
place in the subsequent history of ideas.

\section{The propositional calculus of \emph{Principia}}\label{sec:pm}

\PM{} (1910--13) is a defense of \emph{logicism}, the thesis that mathematics is
reducible to logic. Its opening numbers, $\ast 1$ through $\ast 5$, develop the
propositional calculus that serves as the base of the whole edifice, and it is
exactly this fragment that LT worked in.

\paragraph{Language.} The primitive connectives of PM are negation $\lnot$ and
disjunction $\lor$. Implication is not primitive but \emph{defined},
\begin{equation}
A \imp B \;\;\eqdef\;\; \lnot A \lor B, \tag{$\ast 1.01$}
\end{equation}
and conjunction and equivalence are defined in turn from these. A well-formed
formula is a propositional variable ($p, q, r, \dots$) or is built from
well-formed formulas by $\lnot$ and $\lor$. A historical peculiarity, inherited
from Russell's earlier work, is that although $\lnot$ and $\lor$ are the only
primitives, the axioms themselves are stated using the \emph{defined} sign $\imp$.

\paragraph{Axioms.} PM takes five ``primitive propositions'' for the propositional
calculus:
\[
\begin{array}{lll}
\ast 1.2 & \text{(Taut)} & (p \lor p) \imp p \\[2pt]
\ast 1.3 & \text{(Add)}  & q \imp (p \lor q) \\[2pt]
\ast 1.4 & \text{(Perm)} & (p \lor q) \imp (q \lor p) \\[2pt]
\ast 1.5 & \text{(Assoc)}& \bigl(p \lor (q \lor r)\bigr) \imp \bigl(q \lor (p \lor r)\bigr) \\[2pt]
\ast 1.6 & \text{(Sum)}  & (q \imp r) \imp \bigl((p \lor q) \imp (p \lor r)\bigr)
\end{array}
\]

\paragraph{Rules.} Two rules of inference generate theorems from the axioms. The
first is \emph{modus ponens}, or detachment ($\ast 1.1$): from $A$ and $A \imp B$,
infer $B$. The second is \emph{substitution}: from a theorem $A$ one may infer any
formula obtained by replacing a propositional variable throughout $A$ by an
arbitrary formula. A third operation, licensed by the definitions, is the
\emph{replacement} of any expression by a definitional equivalent---most
importantly the interchange of $A \imp B$ with $\lnot A \lor B$.

\paragraph{Metatheory.} Although PM predates the modern semantic account of
propositional logic, that account was supplied shortly afterward. Post (1921)
proved the system consistent and complete in the truth-functional sense: a formula
is derivable if and only if it is a tautology. Bernays (1926) showed that the axiom
set is not independent---$\ast 1.5$ (Assoc) is derivable from the remaining
four---so PM's propositional basis could be reduced to four axioms. These results
matter for placing LT: the target theory is \emph{complete}, so every
truth-functional validity has a proof; but, as we shall see, LT made no use of
completeness and offered no corresponding guarantee. It sought \emph{a} proof by
plausible means, not \emph{the} proof guaranteed to exist.

\section{Representation of expressions}\label{sec:rep}

LT's most consequential engineering decision was to represent logical expressions
not as character strings but as \emph{list structures}. Each formula was stored as
a hierarchy of \emph{elements}: the main connective was the top element, and its
operands were sub-elements, themselves expressions with their own main connectives,
recursively down to the variables at the leaves (Figure~\ref{fig:lang}a). An
implication $A \imp B$, for instance, is an element whose main connective is $\imp$,
whose left sub-element is the antecedent $A$, and whose right sub-element is the
consequent $B$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figs/fig_language.pdf}
\caption{An expression as (a) a tree of elements and sub-elements and (b) the
corresponding nested list. LT stored formulas as linked list cells of exactly this
kind; the notation is the direct ancestor of the LISP S-expression.}
\label{fig:lang}
\end{figure}

This representation, expressed in IPL as chains of linked cells, made the structural
operations of logic---finding the main connective, extracting a subexpression,
substituting for a variable, testing two expressions for identity---into simple
list manipulations rather than fragile string surgery (Figure~\ref{fig:lang}b).
List processing was invented for precisely this need, and the idea propagated:
McCarthy's LISP a few years later generalized the same conception of symbolic
computation over list structure. Alongside each expression LT also kept a cheap
\emph{description}---a small tuple of features such as the number of distinct
variables and the depth of nesting---that its heuristics would consult without
having to inspect the full expression. We return to these descriptions in
Section~\ref{sec:exec}.

\section{The three rules as operations}\label{sec:rules}

At the level of legal inference LT could do exactly three things, corresponding to
PM's rules:
\begin{enumerate}
\item \textbf{Substitution.} Replace every occurrence of a variable in a known
theorem by a chosen expression, uniformly. This specializes a schematic theorem to
the case at hand.
\item \textbf{Replacement.} Exchange a subexpression for its definitional
equivalent, chiefly $A \imp B \leftrightarrow \lnot A \lor B$. This lets the same
formula be viewed either as an implication or as a disjunction, according to which
is useful.
\item \textbf{Detachment.} From $A$ and $A \imp B$, infer $B$ (modus ponens).
\end{enumerate}
These three operations are \emph{sound} but say nothing about \emph{search}: they
tell us which steps are legal, not which to take. The intelligence of LT lay one
level up, in the methods that decided how to bring these operations to bear on a
goal.

\section{The four methods}\label{sec:methods}

LT worked \emph{backward} from the theorem to be proved. Given a goal, its executive
tried up to four methods in a fixed order; each either closed the goal outright or
replaced it with a simpler subproblem (Figure~\ref{fig:methods}).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figs/fig_methods.pdf}
\caption{The four methods. \textsc{Substitution} closes a goal directly; the other
three reduce a goal $G$ to a single new subproblem, using a known axiom or theorem
as the pivot.}
\label{fig:methods}
\end{figure}

\begin{description}
\item[Substitution.] Search the known axioms and theorems for one that can be turned
into the goal by substitution (and definitional replacement). If the goal is an
\emph{instance} of something already established, it is proved, with no subproblem
generated. This is the only method that can terminate a line of proof.
\item[Detachment.] To prove $B$, look for a known theorem of the form $A \imp B$
(matching its consequent to $B$). If one is found, then by detachment it suffices to
prove its antecedent $A$; so $A$ becomes a new subproblem.
\item[Chaining forward.] When the goal itself is an implication $A \imp C$, look for
a known theorem $A \imp B$ sharing the antecedent. Because implication is
transitive, it then suffices to prove $B \imp C$, which becomes the subproblem.
\item[Chaining backward.] Again for a goal $A \imp C$, look instead for a known
$B \imp C$ sharing the \emph{consequent}; it then suffices to prove $A \imp B$.
\end{description}

Two features of this repertoire are worth emphasizing. First, the methods are
\emph{goal-directed}: they reason from what is to be shown toward what is known,
rather than blindly generating consequences of the axioms. Second, they are a
deliberately \emph{partial} selection of PM's derivational patterns---detachment and
the transitivity of implication are ubiquitous in PM's own proofs. LT did not
attempt every legal move; it attempted a few humanly natural ones. This is the sense
in which its methods are heuristic rather than complete: there are valid theorems no
combination of these four methods will reach, and LT indeed failed on $14$ of the
$52$ theorems it attempted.

\section{The task environment: the theorems of Chapter~2}\label{sec:task}

LT was set to work on the first $52$ theorems of Chapter~2 of \PM{}, attempted in
roughly PM's own numbering. Table~\ref{tab:theorems} lists a representative sample.
The sequence is pedagogically graded: the earliest theorems fall out of a single
axiom by substitution or one detachment, while later ones require several reductions
and the reuse of intermediate results. Because LT added every theorem it proved to
its memory, the effective difficulty of a given theorem depended on how much of the
chapter had already been established when it was attempted---so that, as in PM
itself, the order of presentation is part of the mathematics. It is worth noting
that even so elementary a proposition as the law of identity $p \imp p$
($\ast 2.08$) is not an axiom and must be derived, typically by chaining an instance
of $\ast 1.3$ (Add) with an instance of $\ast 1.2$ (Taut) through the transitivity
of implication.

\begin{table}[htbp]
\centering\small
\caption{A representative sample of the Chapter-2 theorems LT attempted, in PM's
numbering. LT proved them cumulatively, each becoming available for the proofs of
those that follow.}
\label{tab:theorems}
\begin{tabular}{@{}lll@{}}
\toprule
No. & Statement & Name / role\\
\midrule
$\ast 2.01$ & $(p\imp\lnot p)\imp\lnot p$ & \emph{reductio ad absurdum}\\
$\ast 2.02$ & $q\imp(p\imp q)$ & \\
$\ast 2.03$ & $(p\imp\lnot q)\imp(q\imp\lnot p)$ & transposition\\
$\ast 2.05$ & $(q\imp r)\imp\bigl((p\imp q)\imp(p\imp r)\bigr)$ & syllogism\\
$\ast 2.06$ & $(p\imp q)\imp\bigl((q\imp r)\imp(p\imp r)\bigr)$ & syllogism\\
$\ast 2.08$ & $p\imp p$ & identity\\
$\ast 2.15$ & $(\lnot p\imp q)\imp(\lnot q\imp p)$ & transposition\\
$\ast 2.17$ & $(\lnot q\imp\lnot p)\imp(p\imp q)$ & transposition\\
$\ast 2.21$ & $\lnot p\imp(p\imp q)$ & \\
$\ast 2.85$ & $\bigl((p\lor q)\imp(p\lor r)\bigr)\imp\bigl(p\lor(q\imp r)\bigr)$ & improved by LT\\
\bottomrule
\end{tabular}
\end{table}

\section{Executive control and heuristic search}\label{sec:exec}

The methods generate a \emph{tree} of subproblems, and some discipline is needed to
explore it without drowning in possibilities. This was the job of the
\emph{executive routine} (Figure~\ref{fig:exec}). Presented with a goal, the
executive first tried the substitution method against the store of known results; if
that failed it applied detachment and the two chaining methods, each of which might
spawn a subproblem, and it then recursed on those subproblems. Crucially, the store
of ``known results'' grew as work proceeded: LT attempted the theorems of Chapter~2
roughly in PM's own order, and each theorem it proved was added to memory and made
available for the proofs of later, harder theorems---exactly the cumulative
structure by which PM itself is built.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.92\textwidth]{figs/fig_executive.pdf}
\caption{The executive control cycle. Each subproblem is first tested against
memory by substitution; failing that, the reduction methods are applied under the
similarity test, and their subproblems re-enter the cycle under bounds on depth and
effort. Animated searches driven by this cycle accompany the volume (see the Supplementary animations).}
\label{fig:exec}
\end{figure}

The central difficulty is combinatorial. Even in so small a language, the number of
substitutions one might make, and of known theorems one might try to detach or
chain, explodes rapidly with depth. Newell, Shaw, and Simon contrasted their
approach with what they called the ``British Museum algorithm''---the exhaustive
generation of all provable formulas in order of length---which, though it would
eventually produce any given theorem, is hopeless in practice. LT's answer was
heuristic pruning, and its principal instrument was the \emph{similarity test}.
Before investing effort in matching a candidate theorem against a goal, LT compared
their cheap descriptions---counts of variables, of levels of nesting, and the
like---and abandoned the attempt at once if the descriptions were too dissimilar for
a match to be possible. A great many futile lines were never entered because a
constant-time comparison ruled them out. The term \emph{heuristic}, in the technical
sense it now carries in artificial intelligence, enters the field here; Newell had
absorbed the notion from Polya's writing on mathematical discovery, and LT gave it a
mechanical realization.

The necessity of such pruning can be felt quantitatively. The rule of substitution
allows \emph{any} formula to be put for a variable, so the set of instances of even
a single axiom is infinite, and the number of ways to combine a growing store of
theorems by detachment and chaining rises steeply with the depth of search. The
``British Museum'' strategy of generating all provable formulas in order of length
would, long before reaching a target of quite modest size, produce an astronomical
quantity of irrelevant well-formed formulas; it is correct in the limit and useless
in practice. Heuristic selection is therefore not an optimization bolted onto a
workable method but the thing that makes the method workable at all.

The similarity test exploits a simple structural fact. Substitution can only make an
expression \emph{larger}: it can add variables and deepen nesting, but it can never
merge two distinct variables into one or flatten structure away. A known theorem $T$
can therefore be specialized to a goal $G$ only if $G$ is at least as rich as $T$ on
the features recorded in their descriptions---at least as many distinct variables,
at least as deep. Comparing the two descriptions is a constant-time operation, and
whenever it fails LT can discard the pairing of $T$ with $G$ without attempting the
far more expensive structural match.

Two further disciplines bounded the search. LT worked under explicit limits on
effort and on memory---the JOHNNIAC's core was small---abandoning subproblems that
grew too large or lines that ran too long. And because the reduction methods each
produce a \emph{simpler} subproblem (a shorter implication, or an antecedent), the
subproblem tree tends toward the axioms rather than away from them. The result is a
search that is neither exhaustive nor guaranteed, but that, guided by structural
resemblance to known results, finds proofs of the kind a person might find, and
sometimes finds them quickly.

\section{A worked example: theorem \texorpdfstring{$\ast 2.85$}{2.85}}\label{sec:example}

The theorem on which LT is most famous for outdoing its source is $\ast 2.85$,
\begin{equation}
\bigl((p \lor q) \imp (p \lor r)\bigr) \;\imp\; \bigl(p \lor (q \imp r)\bigr),
\end{equation}
a form of the distribution of disjunction over implication. Figure~\ref{fig:proof}
shows a proof of it found by the reconstruction, and it illustrates the machinery of
the preceding sections in miniature.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{figs/fig_proof.pdf}
\caption{A proof of $\ast 2.85$ found by the reconstruction. Reading downward, the
goal is reduced by chaining backward, then by detachment against a theorem proved
earlier in the run, to a subproblem that is a direct instance of an axiom. An \animlink{logic_theorist.mp4}{animated walk-through} of this derivation accompanies the volume.}
\label{fig:proof}
\end{figure}

The executive first treats the goal, an implication, by \emph{chaining backward}
through axiom $\ast 1.5$ (Assoc), reducing it to the subproblem
$\bigl((p \lor q) \imp (p \lor r)\bigr) \imp \bigl(q \imp (p \lor r)\bigr)$. That
subproblem is then handled by \emph{detachment} against theorem $2.06$---itself
proved earlier in the same run and remembered---which leaves the antecedent
$q \imp (p \lor q)$ to be shown. And that is nothing other than axiom $\ast 1.3$
(Add) with its variables suitably filled in: the \emph{substitution} method closes
it, and the proof is complete. The derivation is short because the search is free to
assemble whatever combination of remembered results reaches the goal; it is not
constrained to retrace the particular route PM's authors took.

Historically, LT's proof of $\ast 2.85$ was shorter than the proof printed in \PM{},
a fact its authors noted with some pride. Simon showed the machine's proof to
Bertrand Russell, who by one account responded with delight. When Newell and Simon
submitted a note on the result to the \emph{Journal of Symbolic Logic}, it was
declined as a fresh proof of an already-known elementary theorem---the referees, the
story goes, not remarking that one of its authors was a program.

\section{Relationship to \emph{Principia Mathematica}}\label{sec:relation}

LT's relationship to PM is a study in inheritance and inversion. What it
\emph{inherited} was nearly everything concrete: the object language of negation and
disjunction with defined implication; the five primitive propositions verbatim; the
rules of substitution and detachment; and, as its actual problem set, the numbered
theorems of Chapter~2 in something close to their original order, proved cumulatively
so that earlier results support later ones. In a quite literal sense LT's task was to
reconstruct a stretch of PM from the inside.

What it \emph{inverted} was the point of the exercise. \PM{} is a work of
foundations: its proofs are justifications, links in a chain meant to secure
arithmetic upon logic, and their virtue is rigor and completeness, not the manner of
their discovery. The formal system is a static object, and a theorem's proof is a
timeless certificate that it belongs. LT, by contrast, was never interested in
logic for its own sake---by the mid-1950s the ramified apparatus of PM was, as Simon
observed, outmoded for foundational purposes---but in \emph{how proofs are found}.
Its authors were building a theory of human problem solving and needed a
well-defined arena in which to test it; PM's propositional calculus supplied one.
The proofs LT produced were therefore not primarily justificatory but
\emph{investigative}: traces of a search, artifacts of a process that could equally
have failed, and indeed did fail on many theorems.

This inversion has an epistemic edge. Post's theorem guarantees that PM's
propositional calculus is complete---every tautology has a proof---so a mechanical
procedure could in principle certify any propositional theorem whatever. LT
pointedly declined that route. It accepted incompleteness in its method in exchange
for search that was tractable and, its authors argued, psychologically faithful. The
contrast is thus not between two proof systems but between two attitudes toward
proof: PM asks whether a theorem \emph{is} derivable and, being complete, answers
yes for all tautologies; LT asks how a reasoner might \emph{come to derive} one, and
answers only sometimes, in the way that people do. Even the redundancy Bernays
identified in PM's axioms---the superfluity of $\ast 1.5$---is invisible from LT's
standpoint, which cares not about the economy of the axiom set but about the
findability of proofs. The $\ast 2.85$ episode is the emblem of the whole
relationship: the pupil program, working within the master's system, found a route
its authors had missed, precisely because it was searching rather than
transcribing.

\section{Significance, limitations, and legacy}\label{sec:legacy}

Considered as an artifact, LT is narrow: it addressed only the propositional
fragment of PM, proved fewer than three-quarters of the theorems it attempted, and
was bounded at every turn by the tiny memory of its machine. Its incompleteness was
not incidental but constitutive---the price of its heuristic character. It is easy,
in retrospect, to see all the things it could not do.

Considered as a source of ideas, however, its influence is difficult to overstate.
Several strands begin here. The first is \emph{heuristic search}: the treatment of
problem solving as the exploration of a space of states or subproblems, guided by
inexpensive rules of thumb that prune away the futile majority of options. This
conception, generalized from LT's methods and similarity test, became a organizing
principle of artificial intelligence. The second is \emph{list processing}: IPL,
devised to give LT its flexible symbolic memory, established the linked list as the
natural medium of symbolic computation and influenced LISP, in which the field's
symbolic tradition would be carried on. The third is \emph{cognitive simulation}. LT
was intended from the outset as a theory of human thinking rendered precise enough
to run, and it became a template for the information-processing psychology that
Newell and Simon went on to build---most immediately in the General Problem Solver
(1957), which generalized LT's goal-directed reductions into the technique of
means--ends analysis, and eventually in a research program that helped launch the
cognitive revolution. That LT was meant as psychology and not merely as engineering
is not a retrospective gloss: Newell and Simon compared the machine's behavior with
the think-aloud protocols of human subjects working the same problems, treating
agreement and disagreement between program and person as evidence about a theory of
mind. This move---an executable program offered as a precise, testable psychological
theory---was as consequential for cognitive science as the search techniques were for
artificial intelligence.

There is, finally, a reason LT still repays study beyond its historical priority. It
states, in unusually clean form, a distinction that remains central: between
verifying that a conclusion follows and \emph{discovering} that it does. \PM{}
perfected the first; the \LT{} inaugurated the machine pursuit of the second. The
two live together in every automated reasoner since.

\section{Conclusion}\label{sec:concl}

The \LT{} took the propositional calculus of \PM{}---its language, its five axioms,
its rules, and its very theorems---and used it as the arena for a new kind of
question. Representing formulas as list structures, applying substitution,
replacement, and detachment through four goal-directed methods, and holding the
combinatorial explosion at bay with a similarity heuristic under an executive that
learned as it went, it found proofs in the manner of a searching mathematician
rather than a grinding decision procedure. In doing so it inherited PM's system
whole while reversing its purpose, trading the completeness of foundational logic
for the tractability and human resemblance of heuristic discovery---and, in the
proof of $\ast 2.85$, quietly improving on the monument it had set out merely to
imitate.

\chapter{The Theory of Deduction \ (\texorpdfstring{$\ast 1$--$\ast 5$}{*1-*5})}
\begingroup\small\itshape\setlength{\parskip}{0.3em}
This is the first installment of a commentary on the abridged \PM{}
\emph{to} $\ast 56$---the logical core of Whitehead and Russell's system. It treats
the propositional calculus, numbers $\ast 1$ through $\ast 5$: the primitive ideas
and axioms of the theory of deduction, the first cascade of derived theorems, and
the development of conjunction, equivalence, and the propositional ``algebra.'' The
commentary is deliberately hybrid. Each number opens with motivation---what the
authors are trying to secure and why it comes where it does---followed by
proposition-by-proposition remarks that restate the content in modern notation,
explain the proof idea, and connect it to later logic. Because this stretch of \PM{}
is purely truth-functional, every theorem here can be, and has been, verified
mechanically; where that illuminates the text we say so.
\endgroup\bigskip

\section{General introduction}

\subsection{The aim, in one paragraph}
\PM{} (1910--13) is the great monument of \emph{logicism}, the thesis that
mathematics is a part of logic---that its concepts are definable from logical
concepts and its theorems provable from logical axioms. The three volumes attempt to
make good on that thesis by actually carrying out the reduction, building arithmetic,
the theory of relations, and much of analysis on a base of pure logic, in an
explicit formal notation, with proofs written out in full. Whether logicism
\emph{succeeds} is a question the book cannot settle in its own terms---the axioms of
infinity and reducibility, in particular, look less like logic the harder one stares
at them---but the sheer fact of the construction changed what a foundation for
mathematics could look like.

\subsection{Why the propositional calculus, and why first}
Everything in \PM{} rests on the theory of deduction: the logic of
\emph{propositions} joined by ``not,'' ``or,'' ``if--then,'' ``and,'' and ``if and
only if.'' Before one can reason about classes, relations, or numbers, one needs the
inferential glue that holds any proof together, and that glue is the propositional
calculus of $\ast 1$--$\ast 5$. These numbers are also, by a wide margin, the most
accessible part of the book: they involve no quantifiers, no types, no
paradoxes---just five axioms and a rule of inference, from which a long list of
familiar logical laws is extracted. This is the part later reconstructed by hand and
by machine, from Newell, Shaw, and Simon's \textsc{Logic Theorist} in 1956 to the
proof-assistant formalizations of today, and it is the natural place for a commentary
to begin.

\subsection{What ``to $\ast 56$'' contains}
The abridged volume runs through the logical heart of Volume~I. In outline: the
theory of deduction ($\ast 1$--$\ast 5$, propositional logic); the theory of apparent
variables ($\ast 9$--$\ast 14$: quantification, the ramified theory of types and the
axiom of reducibility, identity, and the celebrated theory of definite descriptions);
classes and relations ($\ast 20$--$\ast 43$); and the first steps toward cardinal
arithmetic, on unit classes and couples ($\ast 50$--$\ast 56$). The present
installment covers only the first block. Later installments will take up
quantification and descriptions ($\ast 9$--$\ast 14$), then classes and relations.

\subsection{How to read this commentary}
The register is a hybrid of reader's guide and scholarly commentary. A modern reader
who knows elementary logic should be able to use it to get \emph{through} \PM{};
a more specialized reader should find enough about proof strategy, historical
context, and the connections to later logic to make it worth the shelf. Two standing
conventions. First, we give each proposition in modern notation, reserving \PM{}'s
own dot notation for the primer below and occasional illustration. Second, because
$\ast 1$--$\ast 5$ are truth-functional, we treat semantic validity (being a
tautology) as a check on our reading: every formula we attribute to \PM{} in this
installment has been verified by truth table, and we occasionally note when a
theorem's mechanical proof is instructive.

\section{A note on notation and framework}

\paragraph{Primitive ideas.} \PM{}'s propositional calculus takes as primitive the
notion of an \emph{elementary proposition} and two connectives: negation $\lnot p$
(``not $p$'') and disjunction $p \lor q$ (``$p$ or $q$,'' inclusive). Everything else
in $\ast 1$--$\ast 5$ is \emph{defined}. Implication is the first and most important
definition,
\[
p \imp q \;\;\eqdef\;\; \lnot p \lor q, \tag{$\ast 1.01$}
\]
so \PM{}'s ``if--then'' is material implication from the outset. Conjunction and
equivalence come later, in $\ast 3$ and $\ast 4$, by further definitions.

\paragraph{The assertion sign.} A line of \PM{} asserting a theorem begins with
Frege's turnstile $\vdash$, read ``it is true that.'' The sign is not part of the
object language; it marks the transition from displaying a proposition to
\emph{asserting} it. We generally omit it, since our modern formulas are understood
as assertions.

\paragraph{The dot notation.} \PM{} has no parentheses. Grouping is shown by
\emph{dots}, whose number indicates scope: a connective flanked by more dots binds
more loosely than one flanked by fewer. Thus what we would write
$(p \lor q) \imp (q \lor p)$ appears as $p \lor q \,.\!\imp.\, q \lor p$, the double
dot around $\imp$ making it the main connective. The system is elegant and
maddening in equal measure, and its opacity is one reason \PM{} is more often cited
than read; we translate it away.

\paragraph{Definitions and primitive propositions.} A line tagged \emph{Df} is a
definition, introducing shorthand; a line tagged \Pp{} (``primitive proposition'') is
an axiom or a primitive rule, asserted without proof. The theory of deduction has
exactly one primitive rule of \emph{inference} and a short list of primitive
\emph{propositions}.

\paragraph{The rules.} Two rules move from asserted lines to new ones. The first is
\emph{modus ponens}, or detachment ($\ast 1.1$): from $p$ and $p \imp q$, assert $q$.
The second, used constantly but stated only informally, is \emph{substitution}: in
an asserted proposition one may replace a propositional variable, throughout, by any
proposition. A third, bookkeeping operation is \emph{replacement by definition}:
anything defined may be swapped for its definiens, so that $p \imp q$ and
$\lnot p \lor q$ are interchangeable wherever they occur. These three---detachment,
substitution, and definitional replacement---are the whole engine of $\ast 1$--$\ast
5$.

\paragraph{Modern notation used here.} $\lnot$ negation, $\lor$ disjunction, $\land$
conjunction (\PM{}'s dot), $\imp$ material implication, $\equiv$ material
equivalence (\PM{}'s $\equiv$). Variables $p,q,r,s$ range over propositions.

\section{$\ast 1$\quad Primitive ideas and primitive propositions}

\paragraph{Motivation.} Number $\ast 1$ lays the foundation: it fixes the primitive
vocabulary, defines implication, states the one rule of inference, and posits the
axioms from which the entire propositional calculus---and, mediately, the whole
book---will flow. Everything is chosen for deductive power, not economy or elegance;
the authors want a base ample enough to make the derivations of $\ast 2$--$\ast 5$ go
through smoothly.

After the definition $\ast 1.01$ and the rule of detachment $\ast 1.1$ (with its
companion $\ast 1.11$ governing propositional functions), \PM{} asserts five
primitive propositions. In modern notation:
\[
\begin{array}{lll}
\ast 1.2 & \text{(Taut)} & (p \lor p) \imp p \\[2pt]
\ast 1.3 & \text{(Add)}  & q \imp (p \lor q) \\[2pt]
\ast 1.4 & \text{(Perm)} & (p \lor q) \imp (q \lor p) \\[2pt]
\ast 1.5 & \text{(Assoc)}& \bigl(p \lor (q \lor r)\bigr) \imp \bigl(q \lor (p \lor r)\bigr) \\[2pt]
\ast 1.6 & \text{(Sum)}  & (q \imp r) \imp \bigl((p \lor q) \imp (p \lor r)\bigr)
\end{array}
\]
Three further primitive propositions, $\ast 1.7$, $\ast 1.71$, $\ast 1.72$, are
closure conditions: the negation of an elementary proposition is elementary, the
disjunction of two elementary propositions is elementary, and likewise for
elementary functions. They ensure the primitive operations keep us inside the
intended range and play no role in ordinary derivations.

\paragraph{Remarks.} Three points repay attention. First, \emph{the axioms are stated
with a defined sign}: $\imp$ appears in $\ast 1.2$--$\ast 1.6$ although it is not
primitive, a harmless but revealing inheritance from Russell's earlier practice---the
disjunctive primitives are doing the real work underneath. Second,
\emph{the set is not independent}. Bernays showed in 1926 that $\ast 1.5$ (Assoc) is
derivable from the other four; \PM{}'s basis is redundant, a fact its authors did not
know and would not have minded, since findability of proofs, not axiomatic economy,
was their concern. Third, \emph{the system is complete}. Post proved in 1921 that the
theorems of this calculus are exactly the tautologies: every truth-functional
validity is derivable. That theorem is the backdrop against which everything in
$\ast 2$--$\ast 5$ is a foregone conclusion \emph{semantically}, and yet a real
achievement \emph{syntactically}---the interest lies in the derivations, not the
truths.

\section{$\ast 2$\quad Immediate consequences of the primitive propositions}

\paragraph{Motivation.} With the axioms in place, $\ast 2$ begins to \emph{deduce}.
Its business is to extract from five terse axioms the stock of everyday logical
laws---identity, the syllogism, excluded middle, double negation, transposition,
reductio---that any working logic must have. Read as a whole, $\ast 2$ is a
demonstration that the meagre basis of $\ast 1$ is in fact sufficient: the familiar
principles are not further assumptions but consequences. It is also the number on
which every later proof leans most heavily, and the one the \textsc{Logic Theorist}
took as its proving ground.

\paragraph{Identity and the syllogism.} The first landmark is the law of identity,
\ent{2.08}{p \imp p,}
which, though utterly obvious, is \emph{not} an axiom and must be earned---typically
by chaining an instance of Add ($\ast 1.3$) with Taut ($\ast 1.2$) through the
transitivity of implication. Transitivity itself appears as the two forms of the
hypothetical syllogism,
\ent{2.05}{(q \imp r) \imp \bigl((p \imp q) \imp (p \imp r)\bigr),}
\ent{2.06}{(p \imp q) \imp \bigl((q \imp r) \imp (p \imp r)\bigr),}
which differ only in the order of the premises and each say that implication chains.
These are the workhorses of the entire book: almost every later proof is, at bottom,
a syllogistic chain licensed by $\ast 2.05$ or $\ast 2.06$.

\paragraph{The ``paradoxes'' of material implication.} Because $\imp$ is material,
$\ast 2$ proves several principles that are valid but jar the ear:
\ent{2.02}{q \imp (p \imp q),}
\ent{2.21}{\lnot p \imp (p \imp q),}
\ent{2.24}{p \imp (\lnot p \imp q).}
A true proposition is implied by anything ($\ast 2.02$); a false one implies anything
($\ast 2.21$, \emph{ex falso quodlibet}). These are not defects in the proofs but
consequences of the decision at $\ast 1.01$ to read ``if'' truth-functionally, and
they are worth flagging to a new reader precisely because they are where the material
conditional first bites.

\paragraph{Negation: excluded middle and double negation.} Number $\ast 2$ secures
the classical laws of negation,
\ent{2.11}{p \lor \lnot p,}
\ent{2.12}{p \imp \lnot\lnot p,}
\ent{2.14}{\lnot\lnot p \imp p,}
the last two together giving the equivalence of $p$ with its double negation---the
step that makes the logic classical rather than intuitionistic. (\PM{} has no qualms
here: double negation is proved in both directions and used freely.)

\paragraph{Transposition.} The contraposition laws arrive as a family,
\ent{2.16}{(p \imp q) \imp (\lnot q \imp \lnot p),}
\ent{2.17}{(\lnot q \imp \lnot p) \imp (p \imp q),}
with $\ast 2.15$ and $\ast 2.03$ giving the mixed forms. Together they let one flip an
implication and negate, a move used constantly in later reductio arguments.

\paragraph{Reductio and \emph{consequentia mirabilis}.} Two striking principles close
the important part of $\ast 2$:
\ent{2.01}{(p \imp \lnot p) \imp \lnot p,}
\ent{2.18}{(\lnot p \imp p) \imp p.}
The first is the principle of \emph{reductio ad absurdum} in its purest form---if $p$
implies its own negation, then $p$ is false. The second, sometimes called the
\emph{consequentia mirabilis} or Clavius' law, is its dual and is genuinely
surprising: if the falsehood of $p$ would imply its truth, then $p$ is true. It is
the propositional seed of proof by contradiction.

\paragraph{The famous $\ast 2.85$.} The number ends with a cluster of ``sum'' and
``product'' laws for disjunction and implication, of which the most celebrated is
\ent{2.85}{\bigl((p \lor q) \imp (p \lor r)\bigr) \imp \bigl(p \lor (q \imp r)\bigr).}
This is the theorem for which the \textsc{Logic Theorist} found a proof shorter than
\PM{}'s own---Simon showed it to Russell, who was delighted---and it is a good
emblem of the whole number: an unobvious validity reached by combining, through
detachment and chaining, laws already proved. A reader meeting $\ast 2$ for the first
time can safely treat its seventy-odd propositions as a toolbox and learn the tools
above; the rest are variants and combinations.

\section{$\ast 3$\quad The logical product (conjunction)}

\paragraph{Motivation.} Number $\ast 3$ introduces conjunction and develops its laws.
The point is not novelty---conjunction is definable and adds no expressive
power---but \emph{convenience}: proofs about ``$p$ and $q$'' are ubiquitous, and \PM{}
needs the rules that let premises be combined, split, and shuffled. The number is
best read as building the algebra of ``and'' and its interaction with implication.

\PM{} defines the product from the primitives by De Morgan's recipe,
\[
p \land q \;\;\eqdef\;\; \lnot(\lnot p \lor \lnot q), \tag{$\ast 3.01$}
\]
so that ``$p$ and $q$'' just abbreviates ``not (not-$p$ or not-$q$).'' The essential
laws follow.

\paragraph{Composition and simplification.} One builds a conjunction and takes it
apart:
\ent{2.3\;/\;3.2}{p \imp \bigl(q \imp (p \land q)\bigr),}
\ent{3.26}{(p \land q) \imp p,}
\ent{3.27}{(p \land q) \imp q.}
$\ast 3.2$ says that from $p$ and (separately) $q$ one may assert their conjunction;
$\ast 3.26$ and $\ast 3.27$ (``simplification'') say a conjunction yields each
conjunct. These three are used on nearly every subsequent page.

\paragraph{Importation and exportation.} The hinge between conjunction and iterated
implication:
\ent{3.3}{\bigl((p \land q) \imp r\bigr) \imp \bigl(p \imp (q \imp r)\bigr),}
\ent{3.31}{\bigl(p \imp (q \imp r)\bigr) \imp \bigl((p \land q) \imp r\bigr).}
Exportation ($\ast 3.3$) and importation ($\ast 3.31$) together say that ``$p$ and
$q$ together imply $r$'' is interchangeable with ``$p$ implies that $q$ implies
$r$''---the formal counterpart of discharging premises one at a time. This
equivalence is what makes multi-premise reasoning tractable in a system whose only
rule is detachment.

\paragraph{Assertion, and composition of implications.} A theorem-form of modus
ponens appears as
\ent{3.35}{\bigl(p \land (p \imp q)\bigr) \imp q,}
and the ``composition'' laws let parallel implications be combined,
\ent{3.43}{\bigl((p \imp q) \land (p \imp r)\bigr) \imp \bigl(p \imp (q \land r)\bigr),}
with $\ast 3.45$ (``factor'') and $\ast 3.47$ extending the pattern to conjunctions of
antecedents and consequents. The flavour of $\ast 3$ is exactly this: turning the
handling of ``and'' into reliable, citable machinery.

\section{$\ast 4$\quad Equivalence and the algebra of propositions}

\paragraph{Motivation.} Number $\ast 4$ introduces material equivalence and, with it,
turns the propositional calculus into a genuine \emph{algebra}. Once ``$p \equiv q$''
is available and shown to behave like an equality---reflexive, symmetric,
transitive---one can \emph{rewrite} propositions by substituting equivalents, and the
classical identities (double negation, De Morgan, distribution, commutation,
association) become the transformation rules of that algebra. This is the number that
makes \PM{}'s propositional logic feel like calculation.

Equivalence is defined as mutual implication,
\[
p \equiv q \;\;\eqdef\;\; (p \imp q) \land (q \imp p). \tag{$\ast 4.01$}
\]

\paragraph{Equivalence is an equivalence relation.} \PM{} proves
\ent{4.2}{p \equiv p,}
\ent{4.21}{(p \equiv q) \equiv (q \equiv p),}
\ent{4.22}{\bigl((p \equiv q) \land (q \equiv r)\bigr) \imp (p \equiv r),}
i.e.\ reflexivity, symmetry, and transitivity. These three are quietly foundational:
they license the substitution of equivalents that the rest of the number, and much of
the book, relies on.

\paragraph{Double negation and transposition.}
\ent{4.13}{p \equiv \lnot\lnot p,}
\ent{4.1}{(p \imp q) \equiv (\lnot q \imp \lnot p).}
Double negation now appears as a full equivalence (sharpening $\ast 2.12$/$\ast
2.14$), and transposition is likewise upgraded to an equivalence.

\paragraph{The ``laws of tautology,'' commutation, association.} The idempotence
laws, which Russell calls the principles of tautology,
\ent{4.24}{p \equiv (p \land p),}
\ent{4.25}{p \equiv (p \lor p),}
say that repetition is idle; commutativity ($\ast 4.3$: $p \land q \equiv q \land p$;
$\ast 4.31$: $p \lor q \equiv q \lor p$) and the associative laws that follow complete
the familiar structure.

\paragraph{De Morgan and distribution.} The high points of the number are the duality
and distributive laws,
\ent{4.51}{\lnot(p \land q) \equiv (\lnot p \lor \lnot q),}
\ent{4.4}{p \land (q \lor r) \equiv (p \land q) \lor (p \land r),}
\ent{4.41}{p \lor (q \land r) \equiv (p \lor q) \land (p \lor r),}
together with the companion De Morgan law $\ast 4.5$ and the relations
\ent{4.6}{(p \imp q) \equiv (\lnot p \lor q)}
tying implication back to disjunction. With these, any propositional formula can be
pushed toward a normal form---the practical pay-off of the whole number.

\section{$\ast 5$\quad Miscellaneous propositions}

\paragraph{Motivation.} Number $\ast 5$ is, by its own title, a miscellany: it gathers
further propositional laws---mostly about the interaction of product, sum, and
equivalence---that will be wanted later but did not fit the tidy development of
$\ast 3$--$\ast 4$. It is the shortest and least systematic of the five, and a reader
may treat it as a reference appendix to the propositional calculus rather than a
narrative. A few of its results are worth singling out.

\ent{5.1}{(p \land q) \imp (p \equiv q).}
If two propositions are both true, they are (materially) equivalent---a small law with
outsized use in later equivalence-chasing.

\ent{5.32}{\bigl(p \imp (q \equiv r)\bigr) \equiv \bigl((p \land q) \equiv (p \land r)\bigr).}
A conditional equivalence can be traded for an equivalence of conjunctions; this is
the form in which ``$\equiv$'' is most often manipulated under hypotheses.

\ent{5.6}{\bigl((p \land \lnot q) \imp r\bigr) \equiv \bigl(p \imp (q \lor r)\bigr).}
A case-splitting law relating a conjunctive antecedent to a disjunctive consequent,
useful whenever a proof proceeds by ``either $q$, or else $\dots$''.

Two further curiosities close the number's logical interest. \PM{} proves
\ent{5.13}{(p \imp q) \lor (q \imp p),}
that of any two propositions one implies the other---valid classically, and a small
shock to intuition---and the near-relatives $\ast 5.11$ and $\ast 5.12$. With $\ast
5$ the propositional calculus is complete as a working tool; from $\ast 6$ onward
\PM{} turns to quantification.

\section{Editorial notes and what comes next}

The propositional numbers are the firmest ground in \PM{}, and the part a commentary
can most fully underwrite: because $\ast 1$--$\ast 5$ are truth-functional, every
assertion in them is mechanically checkable, and the Appendix records that check for
each proposition cited above. The difficulty rises sharply at $\ast 9$. There the
quantifiers enter, and with them the ramified theory of types, the axiom of
reducibility, and the two rival treatments of quantification ($\ast 8$ versus $\ast
9$) that mark the difference between the first and second editions---material where
proof strategy and philosophical commitment become entangled and where a commentary
must lean on the primary text and the secondary literature rather than on truth
tables. Installment~II will take up $\ast 9$--$\ast 14$: the theory of apparent
variables, identity, and the theory of definite descriptions, including $\ast 14$'s
famous analysis of ``the.''

\section{Machine verification}

Every propositional formula attributed to \PM{} in this installment was translated
into the primitive vocabulary ($\lnot$, $\lor$, with $\imp$, $\land$, $\equiv$
expanded by their definitions) and evaluated on all truth-value assignments. Each of
the following came out a tautology, as a theorem of the classical propositional
calculus must:
\begin{quote}\small\raggedright
$\ast 1.2$, $\ast 1.3$, $\ast 1.4$, $\ast 1.5$, $\ast 1.6$;\quad
$\ast 2.01$, $\ast 2.02$, $\ast 2.03$, $\ast 2.04$, $\ast 2.05$, $\ast 2.06$, $\ast 2.08$,
$\ast 2.11$, $\ast 2.12$, $\ast 2.13$, $\ast 2.14$, $\ast 2.15$, $\ast 2.16$, $\ast 2.17$,
$\ast 2.18$, $\ast 2.21$, $\ast 2.24$, $\ast 2.25$, $\ast 2.27$, $\ast 2.85$;\quad
$\ast 3.2$, $\ast 3.26$, $\ast 3.27$, $\ast 3.3$, $\ast 3.31$, $\ast 3.35$, $\ast 3.43$,
$\ast 3.45$, $\ast 3.47$;\quad
$\ast 4.1$, $\ast 4.11$, $\ast 4.13$, $\ast 4.2$, $\ast 4.21$, $\ast 4.22$, $\ast 4.24$,
$\ast 4.25$, $\ast 4.3$, $\ast 4.31$, $\ast 4.4$, $\ast 4.41$, $\ast 4.5$, $\ast 4.51$,
$\ast 4.6$, $\ast 4.7$;\quad
$\ast 5.1$, $\ast 5.11$, $\ast 5.12$, $\ast 5.13$, $\ast 5.32$, $\ast 5.6$.
\end{quote}
The definitions $\ast 1.01$ ($\imp$), $\ast 3.01$ ($\land$), and $\ast 4.01$
($\equiv$) are not theorems but stipulations, and are used to carry out the
translation. The five primitive propositions $\ast 1.2$--$\ast 1.6$ are of course
also tautologies, as the completeness of the calculus (Post, 1921) requires.

\chapter{Quantification, Types, Identity, and Descriptions \ (\texorpdfstring{$\ast 9$--$\ast 14$}{*9-*14})}
\begingroup\small\itshape\setlength{\parskip}{0.3em}
This second installment covers the numbers in which \PM{} passes from the
logic of propositions to the logic of \emph{propositional functions}: quantification
over one and several variables ($\ast 9$--$\ast 11$), the theory of types and the
axiom of reducibility ($\ast 12$), the definition of identity ($\ast 13$), and the
theory of definite descriptions ($\ast 14$). This is where \PM{} becomes
philosophically deep and technically contentious---where the quantifiers, the
ramified type hierarchy, and the notorious axiom of reducibility enter, and where
Russell's celebrated analysis of ``the'' is carried out. As before, each number opens
with motivation and continues with commentary on its pivotal propositions in modern
notation, now with more attention to interpretation, since here proof strategy and
philosophical commitment are entangled.
\endgroup\bigskip

\section{Introduction: from propositions to propositional functions}

Installment~I concerned whole propositions combined by connectives. The numbers now
before us make the decisive move to \emph{propositional functions}---expressions like
$\phi x$ (``$x$ is $\phi$'') containing a variable---and to the \emph{quantifiers}
that bind them: $(x).\,\phi x$ (``all $x$ are $\phi$'') and $(\exists x).\,\phi x$
(``some $x$ is $\phi$''). With quantification the system acquires the expressive power
of modern predicate logic, and $\ast 10$--$\ast 11$ are, in effect, \PM{}'s
predicate calculus.

But quantification over functions immediately raises the problem that had nearly
wrecked Russell's project a decade earlier---the paradoxes. If a function may take
itself as argument, one can form ``the function true of just those functions not true
of themselves'' and reproduce the contradiction. \PM{}'s response is the
\emph{ramified theory of types} ($\ast 12$), which stratifies functions by both type
and order and forbids the offending self-application. The cure, however, is almost too
strong: ramification blocks not only the paradoxes but also ordinary mathematics,
which is full of harmless ``impredicative'' definitions (the least upper bound of a
bounded set is defined by quantifying over the very set of upper bounds it belongs to).
To restore mathematics without abandoning the hierarchy, \PM{} adds the \emph{axiom of
reducibility}---the single most criticized assumption in the book. Identity ($\ast
13$) is then defined in terms of predicative functions, and descriptions ($\ast 14$)
receive Russell's famous contextual analysis.

\paragraph{An edition warning.} A reader of the abridged \emph{to $\ast 56$} meets two
treatments of quantification. The first-edition development stands in the main text at
$\ast 9$; the second edition added, in Appendix~A, an alternative $\ast 8$ that
reworks the theory of deduction for propositions with apparent variables (in the
spirit of the stroke-based, Wittgenstein-influenced second-edition Introduction). Both
are printed in the abridged volume. We follow the main-text development ($\ast 9$,
$\ast 10$, $\ast 11$) and remark on the $\ast 8$ alternative at the close.

\section{Notation and framework: what is new}

\paragraph{Propositional functions.} $\phi x, \psi x, \dots$ are expressions
containing a free variable that become propositions when the variable is fixed. \PM{}
is careful, and the modern reader must be too, to distinguish a function $\phi
\hat{x}$ from its value $\phi x$ at an argument.

\paragraph{Real vs.\ apparent variables.} A \emph{real} (free) variable is one left
open; an \emph{apparent} (bound) variable is one governed by a quantifier. A standing
convention of \PM{}, easily missed, is that \emph{asserting} a formula with a free
variable amounts to asserting its universal closure: $\vdash \phi x$ has the force of
$(x).\,\phi x$. Much of $\ast 9$--$\ast 10$ is the careful management of this
convention.

\paragraph{Quantifier notation.} \PM{} writes the universal quantifier $(x).\,\phi x$
and takes it (in $\ast 9$) as primitive; the existential quantifier is defined,
\[
(\exists x).\,\phi x \;\;\eqdef\;\; \lnot\,(x).\,\lnot\phi x. \tag{$\ast 10.01$}
\]
A subscripted connective, as in $\phi x \equiv_x \psi x$, abbreviates a quantified
conditional or biconditional: $(x).\,(\phi x \equiv \psi x)$.

\paragraph{Predicative functions and the shriek.} To state the type restrictions
\PM{} marks \emph{predicative} functions---those, roughly, of the lowest order
compatible with their arguments, involving no apparent function-variables---with an
exclamation point: $\shriek{\phi}x$, read ``$\phi$-shriek $x$.'' The distinction
between $\phi x$ (any function) and $\shriek{\phi}x$ (a predicative one) is exactly
what the axiom of reducibility will bridge.

\paragraph{The type hierarchy, in brief.} Individuals form the bottom type; functions
of individuals the next; functions of those the next; and so on, with the rule that a
function's argument must be of lower type. \emph{Ramification} adds a second index,
\emph{order}, tracking the quantifiers a function's definition contains, so that a
function may not be defined by quantifying over a totality to which it would itself
belong (the vicious-circle principle). We keep the exposition informal; the working
propositions of $\ast 9$--$\ast 11$ can be read with types in the background.

\paragraph{Descriptions.} The inverted iota $\ic x$ begins a definite description:
$(\ic x)(\phi x)$ is ``the $x$ such that $\phi x$,'' or ``the $\phi$.'' The sign
$\mathrm{E}!$ expresses that such a description is satisfied by exactly one thing.
Both are explained in $\ast 14$.

\section{$\ast 9$\quad The theory of apparent variables}

\paragraph{Motivation.} Number $\ast 9$ does the foundational, unglamorous work of
\emph{extending the theory of deduction to quantified propositions}. The propositional
calculus of $\ast 1$--$\ast 5$ knows nothing of quantifiers; $\ast 9$ must show how
$\lnot$ and $\lor$ behave when their arguments contain apparent variables, so that the
whole apparatus of detachment and the primitive propositions carries over. It is the
bridge from the propositional to the functional calculus.

The core is a set of definitions pushing negation and disjunction through
quantifiers. Negation converts the quantifiers into one another,
\ent{9.01}{\lnot\,(x).\,\phi x \;\;\eqdef\;\; (\exists x).\,\lnot\phi x,}
\ent{9.02}{\lnot\,(\exists x).\,\phi x \;\;\eqdef\;\; (x).\,\lnot\phi x,}
and disjunction with a quantifier-free proposition is defined to distribute inward
(\PM{}'s $\ast 9.03$--$\ast 9.06$), e.g.\ $(x).\phi x \,.\!\lor. p$ is defined as
$(x).\,(\phi x \lor p)$. On this basis $\ast 9$ posits the primitive inferential
facts about quantifiers---that an instance follows from a universal, and that an
instance yields an existential,
\ent{9.1}{\phi x \;\imp\; (\exists z).\,\phi z,}
together with the rules needed to extend $\ast 1$'s detachment to the new forms. The
achievement of $\ast 9$ is entirely structural: after it, one may reason with
quantified propositions using the same engine as before.

\section{$\ast 10$\quad The theory of one apparent variable}

\paragraph{Motivation.} If $\ast 9$ is the justification, $\ast 10$ is the
\emph{working predicate calculus}: the laws of the single quantifier that one actually
uses. A modern reader may take $\ast 10$'s two governing rules as basic and treat
$\ast 9$ as their underpinning. Everything characteristic of quantificational
reasoning---instantiation, generalization, and the distribution of quantifiers over
the connectives---is established here.

\paragraph{The two rules.} The pillars are universal instantiation and universal
generalization,
\ent{10.1}{(x).\,\phi x \;\imp\; \phi y,}
\ent{10.11}{\text{from } \vdash \phi y \text{ infer } \vdash (x).\,\phi x,}
the latter with the usual proviso that $y$ is free for $x$ and not otherwise
constrained. Existential generalization is their companion,
\ent{10.24}{\phi y \;\imp\; (\exists x).\,\phi x.}

\paragraph{Distribution laws.} The heart of $\ast 10$ is the interaction of the
quantifier with $\imp$, $\land$, and a side proposition:
\ent{10.21}{(x).\,(p \imp \phi x) \;\equiv\; \bigl(p \imp (x).\,\phi x\bigr),}
\ent{10.22}{(x).\,(\phi x \land \psi x) \;\equiv\; (x).\,\phi x \,\land\, (x).\,\psi x,}
\ent{10.23}{(x).\,(\phi x \imp p) \;\equiv\; \bigl((\exists x).\,\phi x \imp p\bigr),}
\ent{10.28}{(x).\,(\phi x \imp \psi x) \;\imp\; \bigl((x).\,\phi x \imp (x).\,\psi x\bigr).}
In $\ast 10.21$ and $\ast 10.23$ the variable $x$ is not free in $p$; these are the
laws that let a quantifier be moved past a proposition it does not concern, and that
convert a universal antecedent into an existential. The universal distributes over
conjunction exactly ($\ast 10.22$) but over implication only conditionally ($\ast
10.28$, one direction). The existential, dually, distributes over disjunction but only
one way over conjunction,
\ent{10.5}{(\exists x).\,(\phi x \land \psi x) \;\imp\; (\exists x).\,\phi x \,\land\, (\exists x).\,\psi x,}
whose converse fails---a point $\ast 10$ is careful to respect and a classic student
trap.

\section{$\ast 11$\quad The theory of two apparent variables}

\paragraph{Motivation.} Number $\ast 11$ generalizes to several quantifiers, and its
real content is the behavior of quantifiers of \emph{different} kinds when nested---the
subtlest and most error-prone part of elementary logic. It is here that ``for every
$x$ there is a $y$'' is carefully separated from ``there is a $y$ for every $x$.''

\paragraph{Commuting like quantifiers.} Quantifiers of the same kind commute freely,
\ent{11.2}{(x)(y).\,\phi(x,y) \;\equiv\; (y)(x).\,\phi(x,y),}
and likewise for two existentials. Reordering a block of universals, or a block of
existentials, changes nothing.

\paragraph{The one-way law.} Mixed quantifiers do \emph{not} commute; only one
direction holds,
\ent{11.26}{(\exists x)(y).\,\phi(x,y) \;\imp\; (y)(\exists x).\,\phi(x,y),}
and the converse is invalid. That $\ast 11.26$ goes one way only is the formal root of
the difference between ``some $x$ works for all $y$'' (a single universal witness) and
``each $y$ has some $x$'' (a witness that may vary with $y$). \PM{}'s scrupulous
treatment of this asymmetry is one of the places where its pedantry pays off.

\section{$\ast 12$\quad The hierarchy of types and the axiom of reducibility}

\paragraph{Motivation.} Number $\ast 12$ confronts the price of safety. To bar the
paradoxes, \PM{} has stratified functions into the ramified hierarchy: a function's
\emph{order} records the quantifiers used in defining it, and no function may be
defined by quantifying over a totality that includes itself. This honors Russell's
vicious-circle principle, but it is ruinous for analysis. Standard mathematical
objects---the least upper bound of a bounded set of reals, the ancestral of a
relation, definitions ``by induction''---are \emph{impredicative}: they quantify over
collections to which the thing defined belongs, and so land in ever-higher orders,
breaking the theory of real numbers. \PM{}'s remedy is a bold assumption.

\paragraph{The axiom.} The axiom of reducibility asserts that every function, of
whatever order, is coextensive with a \emph{predicative} one:
\ent{12.1}{(\exists \psi).\;\phi x \equiv_x \shriek{\psi} x,}
and its two-variable form $\ast 12.11$ says the same for relations. In words: however
high the order of $\phi$, there is a predicative $\shriek{\psi}$ true of exactly the
same things. Since mathematics cares only about \emph{which} things a function is true
of---its extension---this lets every impredicative definition be replaced, for
mathematical purposes, by a predicative surrogate, and analysis is restored.

\paragraph{Criticism.} No part of \PM{} has drawn more fire, and the authors half
knew it: the second edition's Introduction already calls the axiom a blemish. The
objections are of two kinds. First, it looks \emph{ad hoc}---an existence assumption
introduced precisely to undo the restriction the type theory had just imposed, so that
one wonders why ramify at all. Second, and worse for logicism, it looks like no law of
\emph{logic}. Ramsey (1925) argued that ramification was unnecessary to begin with,
because the semantic paradoxes it also guards against are not mathematical, and that a
\emph{simple} theory of types---keeping type distinctions but dropping the order
hierarchy---would need no reducibility at all; Wittgenstein objected that a genuine
logical truth cannot be, as reducibility is, merely contingently true. Hilbert and
Ackermann recorded the same dissatisfaction. The verdict of history is Ramsey's: the
simple theory of types, adopted by Carnap and given its canonical form by Church,
became standard, and the ramified hierarchy with its axiom was set aside. Russell's own
second-edition experiment (Appendix~B) tried to derive mathematical induction without
reducibility and is now known to contain an error. For the reader of $\ast 12$, the
practical upshot is this: reducibility is doing indispensable work in everything that
follows---most immediately in the definition of identity---and it is the seam at which
\PM{}'s logicism is most visibly strained.

\section{$\ast 13$\quad Identity}

\paragraph{Motivation.} Strikingly, \PM{} does not take identity as primitive: it
\emph{defines} it, and the definition is a formal rendering of Leibniz's principle of
the identity of indiscernibles. Two objects count as identical when they share all
their properties---but ``all their properties'' must be tamed by the type theory, and
this is where the machinery of $\ast 12$ is first cashed out.

\paragraph{The definition.} Identity is defined through predicative functions,
\ent{13.01}{x = y \;\;\eqdef\;\; (\phi).\;\shriek{\phi}x \imp \shriek{\phi}y,}
``$x$ is identical with $y$ if $y$ has every predicative property of $x$.'' The
restriction to predicative $\shriek{\phi}$ is essential---an unrestricted quantifier
over \emph{all} functions would be impredicative and ill-formed---but it appears to
weaken the principle, since it demands agreement only on predicative properties. Here
the axiom of reducibility earns its keep: because every function is coextensive with a
predicative one ($\ast 12.1$), agreement on all predicative functions secures agreement
on all functions whatever, and the definition recovers the full Leibnizian law. The
one-directional $\imp$ suffices, since interchanging $x$ and $y$ yields the converse.

\paragraph{The laws.} From the definition \PM{} proves that identity is an equivalence
relation---reflexive, symmetric, and transitive---
\ent{13.15}{x = x,}
with symmetry and transitivity following at $\ast 13.16$--$\ast 13.17$, together with
the crucial law of substitutivity, that identicals may be substituted in any context
($x = y \imp (\phi x \imp \phi y)$, essentially the definition read forwards). These
are the properties on which every later use of ``$=$''---and, through it, the
definitions of unit class, cardinal number, and much else in $\ast 50$ onward---will
rest.

\section{$\ast 14$\quad Descriptions}

\paragraph{Motivation.} Number $\ast 14$ is the philosophical jewel of the early
\PM{}: the formal home of Russell's theory of descriptions, first announced in ``On
Denoting'' (1905) and widely regarded as a paradigm of analytic method. The problem is
how to treat phrases of the form ``\emph{the} so-and-so.'' Such a phrase looks like a
name, but it may name nothing---``the present King of France,'' ``the greatest prime''
---and if it were a name, sentences containing it would either be meaningless or commit
us to non-existent objects. Russell's solution is to deny that descriptions are names
at all: they are \emph{incomplete symbols}, meaningful only in the context of a whole
sentence, which is analyzed away in favor of quantifiers and identity.

\paragraph{The contextual definition.} \PM{} therefore defines not the description in
isolation but any sentence in which one occurs. Writing $(\ic x)(\phi x)$ for ``the
$\phi$,'' the definition of ``the $\phi$ is $\psi$'' is
\ent{14.01}{\psi(\ic x)(\phi x) \;\;\eqdef\;\; (\exists b).\;\bigl[(x).\,(\phi x \equiv x = b)\bigr] \land \psi b,}
that is: there is something $b$ which is the one and only $\phi$, and $b$ is $\psi$. A
description-sentence thus makes a threefold claim---\emph{existence} (there is a
$\phi$), \emph{uniqueness} (at most one), and \emph{predication} ($\psi$ holds of
it)---none of which requires ``the $\phi$'' to name anything. The companion definition
introduces an existence predicate,
\ent{14.02}{\mathrm{E}!\,(\ic x)(\phi x) \;\;\eqdef\;\; (\exists b).\;(x).\,(\phi x \equiv x = b),}
``the $\phi$ exists,'' meaning exactly that there is one and only one $\phi$.

\paragraph{Scope, and the King of France.} Because a description is eliminated in
context, a sentence containing both a description and a negation is
\emph{ambiguous}---the negation may fall inside or outside the analysis---and \PM{}
marks the intended reading with a scope bracket. Russell's own example makes the
difference vivid. ``The present King of France is not bald'' can be read as
\begin{quote}
\emph{primary} (wide scope): there is exactly one King of France, and he is not bald
\\[-0.2em]
\emph{secondary} (narrow scope): it is not the case that there is exactly one King of
France who is bald,
\end{quote}
which, given that there is no King of France, come apart: the first is \emph{false}
(it asserts a King exists), the second \emph{true} (it merely denies one). The scope
distinction---``primary'' versus ``secondary occurrence''---dissolves what looks like
a violation of excluded middle, and it is a permanent contribution to logic: the
recognition that natural-language definite descriptions carry a scope that must be made
explicit.

\paragraph{Some propositions.} The number then proves the laws that make descriptions
usable: that a description behaves like a genuine term \emph{provided it exists}, so
that from $\mathrm{E}!\,(\ic x)(\phi x)$ one may reason about ``the $\phi$'' almost as
if it were a name (e.g.\ $\ast 14.18$, that if the $\phi$ exists then whatever holds of
everything holds of it); that any true predication of the $\phi$ guarantees its
existence ($\psi(\ic x)(\phi x) \imp \mathrm{E}!\,(\ic x)(\phi x)$, in the primary
sense); and the identity conditions of descriptions. The moral throughout is the one
Russell prized: apparent reference to a dubious object has been \emph{paraphrased
away}, leaving only quantifiers over ordinary things.

\paragraph{Significance.} The theory of descriptions became the model for a whole
style of philosophy---analysis as the replacement of a misleading surface form by a
logically perspicuous one, with ontological economy as the reward. Its influence runs
through Quine's programme and the mid-century debates on reference; its most famous
challenge, Strawson's ``On Referring'' (1950), argued that Russell had mistaken a
presupposition of reference for part of what is asserted. Whatever one makes of that
dispute, $\ast 14$ remains the point where \PM{}'s formal machinery visibly earns its
philosophical keep.

\section{Closing notes}

\paragraph{The $\ast 8$ alternative.} The second edition, persuaded by Wittgenstein
that genuine generality and the stroke should be taken more seriously, replaced the
main-text $\ast 9$ with a new $\ast 8$ in Appendix~A, handling propositions with
apparent variables differently and permitting real variables to be understood more
uniformly. The abridged \emph{to $\ast 56$} prints both, and a careful reader should
know that the ``official'' quantification theory of the first edition ($\ast 9$) and
the second edition's revision ($\ast 8$) are not identical; the working results of
$\ast 10$--$\ast 11$ are common ground.

\paragraph{The through-line.} These six numbers are held together by a single strain:
the paradoxes force the ramified hierarchy; the hierarchy breaks mathematics;
reducibility repairs it at the cost of logical purity; and identity and descriptions
are then built on that repaired foundation. It is the stretch of \PM{} where the
grandeur and the fragility of the logicist project are both most apparent.

\paragraph{Ahead.} Installment~III turns to classes and relations ($\ast 20$--$\ast
43$): the ``no-class'' theory that treats classes, like descriptions, as incomplete
symbols; the calculus of classes and of relations; and the groundwork for the cardinal
arithmetic of $\ast 50$--$\ast 56$ with which the abridged volume closes.

\paragraph{Sources.} Formal statements above follow \PM{} (2nd ed., 1925--27) and the
abridged \emph{to $\ast 56$}; for the definitions of identity ($\ast 13.01$),
reducibility ($\ast 12.1$), and descriptions ($\ast 14.01$--$\ast 14.02$), and for the
predicative-function (``shriek'') notation, I have followed B.~Linsky's ``The Notation
in \emph{Principia Mathematica}'' and A.~D.~Irvine's ``\emph{Principia Mathematica},''
both in the \emph{Stanford Encyclopedia of Philosophy}, checked against the Gutenberg
text of Volume~I. The critical discussion of reducibility draws on Ramsey (1925),
Church (1976), and the standard histories.

\chapter{Classes and Relations \ (\texorpdfstring{$\ast 20$--$\ast 43$}{*20-*43})}
\begingroup\small\itshape\setlength{\parskip}{0.3em}
This installment covers \PM{}'s theory of classes and relations---the
numbers in which the book, having built a logic of quantified propositional
functions, constructs the extensional apparatus on which its arithmetic will rest.
Four blocks are treated: the ``no-class'' theory that renders classes and relations
as incomplete symbols ($\ast 20$--$\ast 21$); the Boolean calculus of classes and
relations ($\ast 22$--$\ast 25$); the calculus of relations proper---descriptive
functions, converses, domains and fields, relative products, restrictions, and images
($\ast 30$--$\ast 38$); and the general products and sums of classes of classes
($\ast 40$--$\ast 43$). This is the most technical stretch of the abridged volume, and
the commentary groups the numbers by function, treating the pivotal definitions in
detail and the surrounding calculus more briskly.
\endgroup\bigskip

\section{Introduction: the extensional turn}

With $\ast 14$ Russell had shown how to speak of ``the so-and-so'' without positing a
mysterious object to be its meaning. The numbers now before us apply the same
strategy twice more, to \emph{classes} and to \emph{relations}. A class such as ``the
class of prime numbers'' looks like a name for a thing---a collection---and classes,
taken as things, had been the source of the paradox. \PM{}'s response is its
celebrated \emph{no-class theory}: class expressions are incomplete symbols, defined
only in context and analyzed away in favor of the propositional functions that
determine them. There are, strictly, no classes in \PM{}'s ontology; there are only
functions and a systematic way of talking \emph{as if} there were classes.

Two features make this workable. The first is \emph{extensionality}: for the purposes
of the class calculus, functions true of exactly the same things are
interchangeable, so that a class is fixed by its members and nothing else. The second
is, once again, the axiom of reducibility, which guarantees that the predicative
function needed to represent a class is always available. On this basis \PM{} recovers
the whole Boolean algebra of classes ($\ast 22$), and---because relations are treated
in exactly parallel fashion, as classes of ordered couples---the algebra of relations
as well ($\ast 23$).

The larger purpose is arithmetic. The later volumes will define a cardinal number as a
class of equinumerous classes, and an ordinal as a class of similar
well-ordered relations; series, limits, and continuity will all be relational. So the
relational vocabulary developed here---the \emph{domain} and \emph{field} of a
relation, its \emph{converse}, the \emph{relative product} that composes two
relations, the \emph{image} of a class under a relation---is not idle machinery but
the toolkit in which numbers and order are about to be built. This installment is,
in effect, the workshop.

\section{Notation: classes, relations, and the relational toolkit}

\paragraph{Classes.} $\hat{z}(\phi z)$ denotes ``the class of $z$ such that $\phi z$,''
and membership is written with the Greek epsilon (for $\grave{\epsilon}\sigma\tau\acute{\iota}$,
``is a''), which we render by the modern $\in$: $x \in \hat{z}(\phi z)$ means $x$
satisfies $\phi$. The class relations are inclusion $\alpha \subset \beta$, and the
Boolean operations product $\alpha \cap \beta$, sum $\alpha \cup \beta$, and complement
$-\alpha$ (within a type). $V$ is the universal class, $\Lambda$ the null class, and
$\exists!\,\alpha$ says $\alpha$ has a member.

\paragraph{Relations.} $\hat{x}\hat{y}\,\phi(x,y)$ denotes the relation in extension
holding between $x$ and $y$ when $\phi(x,y)$. The relational operations we shall meet
are the \emph{descriptive function} $R\ap y$ (``the $R$ of $y$''), the \emph{converse}
$\breve{R}$, the \emph{domain} $D\ap R$, the \emph{converse domain} $\cd\ap R$, the
\emph{field} $C\ap R$, the \emph{relative product} $R \,|\, S$, and the \emph{image}
$R\ap\ap\beta$ of a class $\beta$ under $R$. The raised comma in $R\ap y$, $D\ap R$,
$C\ap R$ is \PM{}'s notation for applying a function to an argument.

\section{$\ast 20$--$\ast 21$\quad The no-class theory of classes and relations}

\paragraph{Motivation.} These two numbers install the extensional framework. Their
task is to define class expressions and relation expressions so that they can be used
freely---in membership statements, in the Boolean calculus, as arguments to further
functions---while committing the system to no classes or relations as entities. It is
the theory of descriptions again, generalized from ``the $\phi$'' to ``the class of
$\phi$'s.''

\paragraph{Classes as incomplete symbols.} A sentence containing a class term is
defined by eliminating the term in favor of the function determining it. Schematically,
to assert something $f$ of the class $\hat{z}(\psi z)$ is to assert that some
predicative function coextensive with $\psi$ satisfies $f$; this is \PM{}'s $\ast
20.01$, and it leans on reducibility to supply the predicative representative. The one
consequence a reader must carry forward is the membership law,
\ent{20.02}{x \in \hat{z}(\phi z) \;\equiv\; \phi x,}
that to be a member of the class of $\phi$'s is just to be a $\phi$. From the
contextual definition \PM{} derives \emph{extensionality}, that coextensive functions
determine the same class,
\ent{20.15}{\bigl[(x).\,\phi x \equiv \psi x\bigr] \;\imp\; \hat{z}(\phi z) = \hat{z}(\psi z),}
so that a class is individuated by its members alone. The philosophical point is
carried in the name: this is the \emph{no-class} theory, on which classes are
\emph{logical fictions}, useful abbreviations with no independent being.

\paragraph{Relations in extension.} Number $\ast 21$ repeats the construction for
dyadic relations, treating a relation in extension as fixed by the couples it
holds between---the relational analogue of a class being fixed by its members. Where
$\ast 20$ writes $\hat{z}(\phi z)$, $\ast 21$ writes $\hat{x}\hat{y}\,\phi(x,y)$, with
a parallel contextual definition and a parallel extensionality: relations holding
between exactly the same pairs are identified. Everything that follows applies the two
theories in tandem.

\section{$\ast 22$--$\ast 25$\quad The Boolean calculus}

\paragraph{Motivation.} With classes available, \PM{} develops their algebra---and in
doing so recovers, inside its logicist system, the algebra of logic that Boole,
Peirce, and Schr\"oder had studied. Numbers $\ast 22$--$\ast 25$ are where \PM{}'s
notation for ``$\subset$,'' ``$\cap$,'' ``$\cup$'' is fixed and their laws proved.

\paragraph{The operations and their laws.} Inclusion and the Boolean operations are
defined by
\ent{22.01}{\alpha \subset \beta \;\eqdef\; (x).\,(x \in \alpha \imp x \in \beta),}
\ent{22.02\text{--}04}{\alpha \cap \beta \;\eqdef\; \hat{x}(x \in \alpha \,\land\, x \in \beta),\quad
\alpha \cup \beta \;\eqdef\; \hat{x}(x \in \alpha \,\lor\, x \in \beta),\quad
-\alpha \;\eqdef\; \hat{x}(x \notin \alpha),}
and from them \PM{} proves the full complement of Boolean laws---commutativity,
associativity, the distributive laws, and the De Morgan laws for classes---each a
direct transcription of the corresponding propositional law of $\ast 3$--$\ast 4$
under the membership equivalence $\ast 20.02$. The calculus of classes is, in this
precise sense, the propositional calculus wearing extensional clothing.

\paragraph{Universal and null classes.} Number $\ast 24$ introduces the two extreme
classes and the existence predicate,
\ent{24.01\text{--}03}{V \;\eqdef\; \hat{x}(x = x),\qquad \Lambda \;\eqdef\; \hat{x}(x \neq x),\qquad
\exists!\,\alpha \;\eqdef\; (\exists x).\,x \in \alpha,}
so that $V$ is the class of everything (of a given type), $\Lambda$ the class of
nothing, and $\exists!\,\alpha$ the assertion that $\alpha$ is non-empty. The
expected laws follow: $\Lambda \subset \alpha \subset V$, $\alpha \cup -\alpha = V$,
$\alpha \cap -\alpha = \Lambda$. Number $\ast 25$ supplies the strict analogues for
relations---the universal relation, the null relation, and the existence of
relations---closing the parallel between the two calculi.

\section{$\ast 30$--$\ast 38$\quad The calculus of relations}

\paragraph{Motivation.} Here \PM{} builds the working theory of relations that the
rest of the enterprise runs on. A relation, for \PM{}, is the fundamental
order-bearing notion---succession, greater-than, membership itself---and this block
gives the operations for handling relations as objects of calculation: turning a
relation into a function, reversing it, extracting the things it relates, composing
two relations, and applying a relation to a whole class.

\paragraph{Descriptive functions.} The pivotal definition---historically the first
modern account of a \emph{function} as a special kind of relation---is that of the
descriptive function,
\ent{30.01}{R\ap y \;\eqdef\; (\ic x)(x\,R\,y),}
``the $R$ of $y$'': the unique $x$ bearing $R$ to $y$, if there is one. This ties the
theory of relations directly to the theory of descriptions of $\ast 14$: ``the father
of $y$,'' ``the successor of $n$,'' ``the limit of $s$'' are all descriptive
functions, defined and well-behaved exactly when the relevant $x$ exists and is
unique. It is the mechanism by which \PM{} recovers ordinary functional notation
inside a logic whose primitive is the relation.

\paragraph{Converse, domain, field.} Three further operations extract structure from a
relation. The converse reverses it,
\ent{31.01}{x\,\breve{R}\,y \;\equiv\; y\,R\,x,}
and the domain, converse domain, and field collect the terms it relates,
\ent{33.01\text{--}03}{D\ap R \;\eqdef\; \hat{x}\{(\exists y).\,x\,R\,y\},\quad
\cd\ap R \;\eqdef\; \hat{y}\{(\exists x).\,x\,R\,y\},\quad
C\ap R \;\eqdef\; D\ap R \cup \cd\ap R,}
the domain being the class of things that bear $R$ to something, the converse domain
the class of things something bears $R$ to, and the field their union. (The
intervening $\ast 32$ isolates, for a fixed term, the classes of its referents and
relata.) These give the vocabulary in which ``the numbers less than $n$'' or ``the
ancestors of $x$'' are expressed.

\paragraph{Relative product.} Composition of relations is the relative product,
\ent{34.01}{x\,(R \,|\, S)\,z \;\equiv\; (\exists y).\,x\,R\,y \,\land\, y\,S\,z,}
``$x$ is an $R$ of an $S$ of $z$''---as ``maternal grandmother'' is ``mother''
relative-multiplied by ``mother.'' Its powers $R^2 = R \,|\, R$, and so on, will be
the raw material of the ancestral relation and hence of mathematical induction in the
numbers beyond $\ast 56$.

\paragraph{Restrictions and images.} The remaining numbers of the block confine and
apply relations. A relation may be limited to a class in its domain or converse
domain ($\ast 35$--$\ast 36$); and, most usefully, a relation carries a whole class to
its image,
\ent{37.01}{R\ap\ap\beta \;\eqdef\; \hat{x}\{(\exists y).\,y \in \beta \,\land\, x\,R\,y\},}
the \emph{plural descriptive function} $R\ap\ap\beta$: the class of all $R$'s of
members of $\beta$---``the parents of the Europeans,'' ``the successors of the
evens.'' Restriction and image are exactly what let one speak of a relation's action
on a set, the relational counterpart of the image of a set under a map. (Number $\ast
38$ adds bookkeeping for treating dyadic operations, like $\alpha + \beta$,
relationally.)

\section{$\ast 40$--$\ast 43$\quad Products and sums of classes of classes}

\paragraph{Motivation.} The final block generalizes intersection and union from two
classes to an entire \emph{class of classes}---the operation of intersecting, or
uniting, all the members of a family at once. This is indispensable for what follows:
defining a cardinal sum requires uniting a family of disjoint classes, and the theory
of series will repeatedly take the product or sum of a whole collection.

\paragraph{General product and sum.} For a class of classes $\kappa$,
\ent{40.01\text{--}02}{p\ap\kappa \;\eqdef\; \hat{x}\{(\alpha).\,\alpha \in \kappa \imp x \in \alpha\},\qquad
s\ap\kappa \;\eqdef\; \hat{x}\{(\exists \alpha).\,\alpha \in \kappa \,\land\, x \in \alpha\},}
the product $p\ap\kappa$ being the class of things belonging to \emph{every} member of
$\kappa$, and the sum $s\ap\kappa$ the class of things belonging to \emph{some} member.
These are the arbitrary intersection $\bigcap\kappa$ and union $\bigcup\kappa$ of
modern set theory. Number $\ast 41$ supplies the relational analogues (the product and
sum of a class of relations), and $\ast 42$--$\ast 43$ collect miscellaneous
results, including the interaction of the relative product with these general
operations---technical lemmas that the later construction of arithmetic will draw on.

\section{Closing notes}

\paragraph{What has been built.} Across $\ast 20$--$\ast 43$ \PM{} has erected a
complete extensional logic: classes and relations introduced as incomplete symbols
resting on reducibility, a Boolean algebra of each, and a rich calculus of relations
with functions, converses, fields, composition, and images. None of it enlarges the
ontology---every class and relation term is in principle eliminable---yet it furnishes
exactly the notions in which number and order can be defined. The extensional turn is
what converts the logic of $\ast 1$--$\ast 14$ into a mathematics.

\paragraph{Ahead.} The abridged volume closes with $\ast 50$--$\ast 56$: the diversity
relation, unit classes, the cardinal couple, and the first steps of cardinal
arithmetic---where the apparatus assembled here is finally turned to defining numbers
themselves. The concluding installment will treat those numbers, after which the four
parts, together with the technical paper on the \textsc{Logic Theorist}, can be
assembled into a single volume.

\paragraph{Sources.} Formal statements follow \PM{} (2nd ed.)\ and the abridged
\emph{to $\ast 56$}, with notation and numbering checked against the Wikipedia
\emph{Glossary of Principia Mathematica}, B.~Linsky's ``The Notation in \emph{Principia
Mathematica}'' and A.~D.~Irvine's ``\emph{Principia Mathematica}'' (both \emph{Stanford
Encyclopedia of Philosophy}), and the Gutenberg text of Volume~I; the reading of the
no-class theory draws on the standard scholarship of Landini and Linsky.

\chapter{Unit Classes and Couples: the First Cardinals \ (\texorpdfstring{$\ast 50$--$\ast 56$}{*50-*56})}
\begingroup\small\itshape\setlength{\parskip}{0.3em}
This concluding installment reaches the destination toward which the whole
abridged volume has been building: the definition of \emph{number}. The numbers
$\ast 50$--$\ast 56$ form \PM{}'s ``Prolegomena to Cardinal Arithmetic,'' and in them
identity and diversity are recast as relations ($\ast 50$), the unit class is defined
($\ast 51$), and the first cardinals are constructed---the number $1$ as the class of
all unit classes ($\ast 52$), and $0$ and $2$ by way of cardinal couples ($\ast
54$)---culminating in the celebrated $\ast 54.43$, the precursor of ``$1+1=2$.''
Ordered pairs then appear as \emph{ordinal} couples ($\ast 55$), and the first
relation-number, the ordinal $2_r$, distinguishes ordinal from cardinal ($\ast 56$).
Here the logicist reduction of arithmetic to logic makes its first concrete payment.
\endgroup\bigskip

\section{Introduction: the threshold of arithmetic}

The abridged \PM{} ends where arithmetic begins. Everything to this point---the
propositional calculus, quantification and types, identity and descriptions, the
extensional theory of classes and relations---has been apparatus. Numbers
$\ast 50$--$\ast 56$ put that apparatus to its first mathematical use, defining the
smallest cardinals and the ordered pair, and reaching, in $\ast 54.43$, the exact
threshold of the claim that $1+1=2$.

The governing idea is the Frege--Russell conception of number, and it is worth stating
plainly because it can seem strange. A cardinal number is not, for \PM{}, a primitive
object; it is a \emph{property of classes}---the property two classes share when their
members can be paired off one-to-one---and \PM{} reifies that property in the only
material it allows itself, as the \emph{class of all classes} having it. The number
$1$ \emph{is} the class of all one-membered classes; the number $2$ \emph{is} the
class of all two-membered classes; a number counts by being the collection of all the
collections of that size. This is logicism cashed out: numbers turn out to be
logical objects, definable with no vocabulary beyond that of classes and relations.

\PM{} approaches this in miniature here, defining $0$, $1$, and $2$ directly (the
general definition of a cardinal, as the class of all classes similar to a given one,
awaits $\ast 100$ in Volume~II). By $\ast 56$ it has just enough---the numbers up to
two, and the ordered pair---to make the cardinal/ordinal distinction and to stand at
the door of arithmetic proper. That is why the abridged volume stops here: it is a
natural resting point, the moment the machine first produces a number.

\section{$\ast 50$\quad Identity and diversity as relations}

\paragraph{Motivation.} Identity was defined in $\ast 13$ as a propositional function.
To use it in the calculus of relations---as a thing with a domain, a converse, a
relative product---it must be recast as a \emph{relation in extension}. Number
$\ast 50$ does this, and introduces its complement, diversity.

\ent{50.01}{I \;\eqdef\; \hat{x}\hat{y}\,(x = y),}
\ent{50.02}{J \;\eqdef\; -I,}
so that $I$ is the identity-relation (each thing bears $I$ to itself and nothing else)
and $J$, its relational complement, is diversity, the relation each thing bears to
everything other than itself. These will recur constantly: the unit class of $x$,
next, is essentially the class of things identical with $x$, and ``two'' will be
built on things being \emph{diverse}.

\section{$\ast 51$\quad Unit classes}

\paragraph{Motivation.} Before there can be a number one, there must be the classes it
counts: the \emph{unit classes}, or singletons. Number $\ast 51$ defines the singleton
and---crucially---insists on the distinction between an object and its unit class.

\ent{51.01}{\uc\ap x \;\eqdef\; \hat{y}\,(y = x),}
the class $\uc\ap x$ whose sole member is $x$. The single most important point in the
number, and a persistent source of confusion it is careful to prevent, is that $x$ and
$\uc\ap x$ are \emph{not the same}: $x$ is a member, $\uc\ap x$ is a class, and they
live at different type levels. (Confounding the two is precisely the kind of
type-error the hierarchy of Installment~II exists to forbid.) Whitehead and Russell
even remark that this distinction, though it may look like pedantry, is one whose
neglect breeds contradiction. The unit class is a genuine act of construction: it
lifts an object into the world of classes, where it can be counted.

\section{$\ast 52$\quad The cardinal number 1}

\paragraph{Motivation.} Here \PM{} defines its first number. The definition is the
paradigm case of the Frege--Russell idea, and everything about the treatment of
number in the book is visible already in it.

\ent{52.01}{1 \;\eqdef\; \hat{\alpha}\,\{(\exists x).\,\alpha = \uc\ap x\},}
the number $1$ is the class of all $\alpha$ that are the unit class of something---
that is, the class of all one-membered classes. Note what has and has not been done.
\PM{} has \emph{not} produced an object called ``one'' standing behind the numeral; it
has produced the extension of the property \emph{being a singleton}. To say ``$\alpha$
has one member'' is just to say $\alpha \in 1$. Counting has been reduced to
membership, and the number to a class---a reduction of arithmetic to logic in its
first and cleanest instance. The number is then shown to be non-empty and to obey the
laws one expects of ``one''; these are the propositions $\ast 52$ goes on to prove.

\section{$\ast 53$\quad Miscellaneous propositions involving unit classes}

\paragraph{Motivation.} A short, preparatory number. It collects the facts about unit
classes---their interaction with $V$, $\Lambda$, union, and intersection, and with the
existence predicate---that the construction of couples in $\ast 54$ will need. It is to
$\ast 52$ what $\ast 5$ was to $\ast 4$: bookkeeping in the service of what follows,
and a reader may pass through it quickly.

\section{$\ast 54$\quad Cardinal couples}

\paragraph{Motivation.} Number $\ast 54$ builds the two-membered classes and, with
them, the numbers $0$ and $2$. It is the home of the volume's most famous proposition.

\paragraph{Zero and two.} The extreme and the next cardinal are defined in the same
style as $1$,
\ent{54.01}{0 \;\eqdef\; \uc\ap \Lambda,}
\ent{54.02}{2 \;\eqdef\; \hat{\alpha}\,\{(\exists x)(\exists y).\,x \neq y \,\land\, \alpha = \uc\ap x \cup \uc\ap y\}.}
Zero is the class whose only member is the empty class---the one and only class with
no members---so that $0$ is a unit class, though a number; and $2$ is the class of all
classes consisting of two \emph{distinct} things, a union of two unit classes with
$x \neq y$. The clause $x \neq y$ is where diversity ($\ast 50$) earns its place: without
it, $\uc\ap x \cup \uc\ap y$ might collapse to a singleton.

\paragraph{The famous proposition.} \PM{} then proves
\ent{54.43}{\alpha, \beta \in 1 \;\;\imp\;\; \bigl(\alpha \cap \beta = \Lambda \;\equiv\; \alpha \cup \beta \in 2\bigr),}
in words: if $\alpha$ and $\beta$ are each unit classes, then they are disjoint if and
only if their union is a couple. To this proposition Whitehead and Russell append the
note that, once arithmetical addition has been defined, it will follow that $1+1=2$.
The connection is exact. Cardinal addition (defined only in Volume~II, at $\ast 110$)
takes two disjoint representative classes, one from each summand, and asks which
cardinal their union falls under; to compute $1+1$ one takes two disjoint unit
classes and unites them, and $\ast 54.43$ guarantees the result is a couple---a member
of $2$---whichever representatives one chose. The identity $1+1=2$ is thus latent
here, and discharged in Volume~II at $\ast 110.643$, beneath which stands the book's
driest and most quoted line: ``The above proposition is occasionally useful.

\paragraph{The legend.} This is the origin of the popular image of \PM{} as the book
that ``takes hundreds of pages to prove $1+1=2$.'' The image is half right. The result
does arrive late, because \PM{} refuses to assume any of arithmetic and insists on
defining number, addition, and the couple from logic alone; but the length is the
whole point---it is the measure of how much logic a single arithmetical truth turns
out to contain.

\section{$\ast 55$\quad Ordinal couples}

\paragraph{Motivation.} The couple of $\ast 54$ is \emph{unordered}: $\uc\ap x \cup
\uc\ap y$ is the same class as $\uc\ap y \cup \uc\ap x$. But mathematics constantly
needs \emph{ordered} pairs---first and second, antecedent and consequent, argument and
value. Number $\ast 55$ supplies the ordered pair, and does so in a way characteristic
of \PM{}: not as a class, but as a \emph{relation}.

\ent{55.01}{x \downarrow y \;\eqdef\; \hat{z}\hat{w}\,(z = x \,\land\, w = y),}
the ordinal couple $x \downarrow y$ is the relation holding \emph{only} between $x$
(as referent) and $y$ (as relatum), and in that order. Because $x \downarrow y$ and
$y \downarrow x$ are different relations, order is captured. It is worth pausing on
this: the ordered pair, which modern set theory builds by Kuratowski's device
$\{\{x\},\{x,y\}\}$, appears in \PM{} two decades earlier as a primitive-looking
relation. \PM{} makes the ordered pair fundamental and the relation primary, where
later set theory makes the class primary and defines the pair within it---a small but
telling difference in what each system treats as bedrock.

\section{$\ast 56$\quad The ordinal number $2_r$}

\paragraph{Motivation.} Finally, the volume distinguishes the ordinal from the
cardinal at its first opportunity. The cardinal $2$ counts unordered pairs; the
ordinal $2_r$ concerns the \emph{ordered} ones, and is defined as their class.

\ent{56.01}{2_r \;\eqdef\; \hat{R}\,\{(\exists x)(\exists y).\,x \neq y \,\land\, R = x \downarrow y\},}
the class of all ordinal couples---all relations that are a single ordered pair of
distinct terms. The subscript $r$ marks a \emph{relation-number}: where a cardinal is
a class of similar classes, an ordinal (relation-number) is a class of
\emph{ordinally similar relations}. That cardinal $2$ and ordinal $2_r$ are different
objects---one a class of classes, the other a class of relations---is not a defect but
the first appearance of a distinction that pervades mathematics: two things versus two
things \emph{in an order}. \PM{} reaches exactly this distinction, and no further, before
the abridged volume closes.

\section{Closing notes}

\paragraph{What the volume has accomplished.} From five propositional axioms and a
single rule of inference, \emph{to $\ast 56$} has traveled to the definition of the
numbers $0$, $1$, and $2$, the ordered pair, and the cardinal/ordinal distinction---
the entire journey conducted in logical vocabulary, positing no numbers, no classes,
and no relations as primitive entities. Whether the journey \emph{vindicates}
logicism is, as we have seen, contestable: it leans at crucial points on the axiom of
reducibility and, beyond this volume, on the axiom of infinity, neither of which is
obviously a truth of logic. But as a demonstration that arithmetic \emph{can} be
spun from logical thread, the construction that ends here is without precedent.

\paragraph{Beyond $\ast 56$.} Volume~II opens the cardinal arithmetic proper: the
general definition of a cardinal number ($\ast 100$), the operations of addition,
multiplication, and exponentiation ($\ast 110$--$\ast 117$)---where $1+1=2$ is at last
discharged---and the theory of finite and infinite ($\ast 118$--$\ast 126$), which is
where the axiom of infinity must be invoked. Volume~III reaches the ordinals and the
real numbers. The abridged reader, having watched number \emph{begin}, is left at the
most inviting possible cliffhanger.

\paragraph{On assembly.} With this installment the commentary spans $\ast 1$--$\ast
56$ in four parts: the theory of deduction ($\ast 1$--$\ast 5$); quantification, types,
identity, and descriptions ($\ast 9$--$\ast 14$); classes and relations ($\ast
20$--$\ast 43$); and unit classes and couples ($\ast 50$--$\ast 56$). These, together
with the technical retrospective on the \textsc{Logic Theorist}---the program that
first read this book by machine---can now be gathered into a single volume, with
unified front matter, notation, and pagination.

\paragraph{Sources.} Formal statements follow \PM{} (2nd ed.)\ and the abridged
\emph{to $\ast 56$}; the statement of $\ast 54.43$ and its note were checked against
the University of Michigan scan of Volume~I (p.~379), and section titles against the
volume's own table of contents. Notation and numbering were checked against the
Wikipedia \emph{Glossary of Principia Mathematica} and B.~Linsky's ``The Notation in
\emph{Principia Mathematica}'' (\emph{Stanford Encyclopedia of Philosophy}); the
account of the Frege--Russell definition of number and of the $1+1=2$ result follows
the standard literature and A.~D.~Irvine's \emph{SEP} entry.

\chapter*{Supplementary animations}
\addcontentsline{toc}{chapter}{Supplementary animations}

Three short animations accompany the opening retrospective. Each is generated directly
from the reconstruction's own search trace---not re-enacted by hand---so the node counts
and derivations shown are the ones the program actually produced.
\begin{itemize}\setlength{\itemsep}{2pt}
\item \animlink{logic_theorist.mp4}{\emph{The derivation of $\ast 2.85$}}---a short
walk-through of the proof in Figure~\ref{fig:proof}, built from the real search trace
(some $49{,}642$ sub-problems examined before the proof was found).
\item \animlink{logic_theorist_real_search.mp4}{\emph{The real search on $\ast 2.08$}}
($p \imp p$)---the genuine fifteen-node search, showing the methods tried in order, the
dead ends and depth cut-offs, the detection of cycles, and the backtracking that
precedes the one-step proof.
\item \animlink{logic_theorist_search_206.mp4}{\emph{The real search on $\ast 2.06$}}
(the hypothetical syllogism)---a deeper twenty-node search in which three opening moves
balloon the formula into dead ends before the fourth reduces it to an instance of an
axiom.
\end{itemize}
\noindent\footnotesize
The three animations are hosted together in an ArcGIS StoryMap at the Relic \{Code\}
Lab:\ \animlink{}{\nolinkurl{storymaps.arcgis.com/stories/a467b48e71e54a84824c0aeec0682adb}}.
Any link in this volume opens that story; a timed caption (\texttt{.srt}) file is
available for each animation.


\normalsize

\begin{thebibliography}{99}
\small
\bibitem{wr} A.~N.~Whitehead and B.~Russell, \emph{Principia Mathematica},
Cambridge University Press, 1910--1913; 2nd ed., 1925--1927; abridged as
\emph{Principia Mathematica to $\ast 56$}, 1962.
\bibitem{nss1957} A.~Newell, J.~C.~Shaw, and H.~A.~Simon, ``Empirical explorations of
the logic theory machine: a case study in heuristics,'' \emph{Proc. Western Joint
Computer Conference}, 1957, pp.~218--230.
\bibitem{ns1956} A.~Newell and H.~A.~Simon, ``The logic theory machine: a complex
information processing system,'' \emph{IRE Transactions on Information Theory}, vol.~IT-2,
no.~3, 1956, pp.~61--79.
\bibitem{gps} A.~Newell, J.~C.~Shaw, and H.~A.~Simon, ``Report on a general
problem-solving program,'' \emph{Proc. International Conference on Information
Processing}, 1959, pp.~256--264.
\bibitem{post1921} E.~L.~Post, ``Introduction to a general theory of elementary
propositions,'' \emph{American Journal of Mathematics}, vol.~43, 1921, pp.~163--185.
\bibitem{bernays1926} P.~Bernays, ``Axiomatische Untersuchung des Aussagen-Kalk\"uls
der \emph{Principia Mathematica},'' \emph{Mathematische Zeitschrift}, vol.~25, 1926,
pp.~305--320.
\bibitem{russell1905} B.~Russell, ``On Denoting,'' \emph{Mind}, vol.~14, 1905,
pp.~479--493.
\bibitem{ramsey1925} F.~P.~Ramsey, ``The Foundations of Mathematics,'' \emph{Proc.
London Mathematical Society}, 1925.
\bibitem{strawson1950} P.~F.~Strawson, ``On Referring,'' \emph{Mind}, vol.~59, 1950,
pp.~320--344.
\bibitem{godel1944} K.~G\"odel, ``Russell's Mathematical Logic,'' in P.~A.~Schilpp
(ed.), \emph{The Philosophy of Bertrand Russell}, 1944.
\bibitem{church1976} A.~Church, ``Comparison of Russell's Resolution of the Semantical
Antinomies with that of Tarski,'' \emph{Journal of Symbolic Logic}, vol.~41, 1976,
pp.~747--760.
\bibitem{linsky-notation} B.~Linsky, ``The Notation in \emph{Principia Mathematica},''
\emph{Stanford Encyclopedia of Philosophy}.
\bibitem{irvine} A.~D.~Irvine, ``\emph{Principia Mathematica},'' \emph{Stanford
Encyclopedia of Philosophy}.
\bibitem{linsky2011} B.~Linsky, \emph{The Evolution of Principia Mathematica: Bertrand
Russell's Manuscripts and Notes for the Second Edition}, Cambridge University Press, 2011.
\bibitem{griffin-linsky} N.~Griffin and B.~Linsky (eds.), \emph{The Palgrave Centenary
Companion to Principia Mathematica}, Palgrave Macmillan, 2013.
\bibitem{gguinness} I.~Grattan-Guinness, \emph{The Search for Mathematical Roots,
1870--1940}, Princeton University Press, 2000.
\bibitem{glossary} \emph{Glossary of Principia Mathematica}, Wikipedia (notation and
star-number reference).
\end{thebibliography}
\end{document}